\documentclass[11pt,letterpaper,oneside,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}

\usepackage{mathtools}
\usepackage{amssymb}
\usepackage{amsthm}

\usepackage{xcolor}
\usepackage{tikz}
\usepackage{booktabs}
\usetikzlibrary{arrows.meta,calc}
\definecolor{deepblue}{RGB}{28,66,120}
\definecolor{deepteal}{RGB}{0,101,93}

\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=deepblue,
  citecolor=deepblue,
  urlcolor=deepblue,
  bookmarksnumbered=true,
  bookmarksdepth=3,
  pdftitle={A Proof of the Big Line or Big Clique Conjecture},
  pdfauthor={Scott Duke Kominers},
  pdfsubject={Point visibility in the plane}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem*{example}{Example}

\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}

\newcommand{\cF}{\mathcal{F}}
\newcommand{\na}{\mathrm{na}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\clR}{\overline{\R}}
\newcommand{\proofpart}[1]{\par\noindent\emph{#1.}\enspace\ignorespaces}

\title[The Big Line or Big Clique Conjecture]
  {A Proof of the Big Line or Big Clique Conjecture}
\author{Scott Duke Kominers}
\address{Harvard Business School; Department of Economics and Center of
  Mathematical Sciences and Applications, Harvard University; and
  a16z Frontier Research}
\email{kominers@fas.harvard.edu}
\date{December 12, 2026 $\cdot$ Preliminary Version}

\begin{document}

\begin{abstract}
We prove the conjecture of K\'ara, P\'or, and Wood that, for fixed
$k$ and $\ell$, every sufficiently large finite set of points in
the plane contains $k$ collinear points or $\ell$ pairwise visible
points.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:introduction}

Let $P$ be a finite set of points in the plane. Two distinct points
of $P$ \emph{see} one another if the open segment joining them
contains no point of $P$. Any point of $P$ on that segment is a
\emph{blocker} of the pair. The \emph{visibility graph} on $P$
joins visible pairs. Its cliques are the sets of pairwise visible
points.

We prove the following long-standing conjecture of K\'ara, P\'or,
and Wood \cite[Conjecture~2]{KPW}.

\begin{theorem}
\label{thm:main}
For all positive integers $k,\ell$ there is an $N(k,\ell)$ such that
every finite set of at least $N(k,\ell)$ points in the real plane
contains $k$ collinear points or $\ell$ pairwise visible points.
\end{theorem}

We would like to find a clique by induction among the neighbors
of a point $p$ and then adjoin $p$. Passing to the neighbors
alone, however, may remove a blocker and create a new visibility
edge (Figure~\ref{fig:island}, left).

Visibility is preserved on an \emph{island} of $P$, a set
$W=P\cap C$ with $C$ convex. Equivalently, $P\cap\conv(W)=W$, where
$\conv(W)$ is the convex hull of $W$ (Figure~\ref{fig:island}, right).
Every blocker of a pair in $W$ belongs to $W$, so the visibility
graph of $W$ is the subgraph induced by $W$ in the visibility graph
of $P$. An island of $W$ is itself an island of $P$.

We thus prove Theorem~\ref{thm:main} by way of the following
strengthening.

\begin{theorem}
\label{thm:island}
For all integers $k\ge4$ and $M\ge1$, every sufficiently large
finite planar set $P$ with no $k$ collinear points has an island
$W$ of size $M$ and a point $p\in P\setminus W$ that sees every
point of $W$.
\end{theorem}

\begin{figure}[!htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,font=\small,
      sight/.style={deepblue,semithick},
      edge/.style={deepteal,semithick},
      hidden/.style={orange!63!black,densely dashed,semithick}]
    \foreach \i/\offset in {0/0,1/8.05}{
      \begin{scope}[xshift=\offset cm]
        \coordinate (p) at (0,0);
        \coordinate (a) at (3.45,1.08);
        \coordinate (b) at (6.3,-1.08);
        \coordinate (c) at (3.45,-1.08);
        \coordinate (r) at (1.93,0);
        \coordinate (s) at ($(a)!.5!(b)$);
        \ifnum\i=0
          \draw[sight] (a)--(p)--(b) (p)--(r);
          \draw[edge] (a)--(r)--(b);
          \draw[hidden] (a)--(b) (r)--(s);
          \fill[deepteal] (b) circle (2pt);
          \fill[orange!63!black] (s) circle (2pt);
          \fill[black!53] (c) circle (1.8pt);
        \else
          \fill[deepteal!13] (a)--(r)--(c)--cycle;
          \draw[edge] (a)--(r)--(c)--cycle;
          \draw[sight] (a)--(p)--(c) (p)--(r);
          \node[deepteal] at (2.92,0) {$W$};
          \fill[deepteal] (c) circle (2pt);
          \foreach \v in {s,b}
            \fill[black!53] (\v) circle (1.8pt);
        \fi
        \fill[deepblue] (p) circle (2pt);
        \foreach \v in {a,r}
          \fill[deepteal] (\v) circle (2pt);
        \node[left=2pt] at (p) {$p$};
        \node[above=1pt] at (a) {$a$};
        \node[below=1pt] at (b) {$b$};
        \node[below=1pt] at (c) {$c$};
        \node[above=1pt,xshift=-2.5pt] at (r) {$r$};
        \node[above right=0pt] at (s) {$s$};
      \end{scope}
    }
  \end{tikzpicture}
  \caption{Two triples of neighbors of $p$ in the same set. On the left,
    $r$ hides $s$ from $p$. Recomputing visibility among the neighbors
    of $p$ makes $a,r,b$ a clique, although $s$ blocks $a,b$ in $P$.
    On the right, $W=\{a,r,c\}$ is an island. Any blocker of a
    pair in $W$ would lie in the shaded triangle. Adjoining $p$
    to this clique gives a $4$-clique in $P$.}
  \label{fig:island}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:island}]
We induct on $\ell$, as Leuchtner, Nicol\'as, and Suk \cite{LNS}
suggested for $k=4$. The result is immediate if $k\le3$ or $\ell=1$.
Otherwise apply Theorem~\ref{thm:island} with $M=N(k,\ell-1)$.
If $P$ has no $k$ collinear points, induction gives an
$(\ell-1)$-clique in $W$. It remains a clique in $P$, and
adjoining the point $p$ that sees all of $W$ gives an $\ell$-clique.
\end{proof}

For $k=4$, Theorem~\ref{thm:island} is equivalent to a conjecture
of Leuchtner, Nicol\'as, and Suk \cite[Conjecture~4]{LNS}. For
$n\ge2$, let $f(n)$ be the largest $M$ for which every $n$-point
set with no four collinear points has an $M$-point island in some
point's neighborhood. They conjectured that $f(n)\to\infty$.
The equivalence follows since intersecting an island with a
suitable half-plane gives an island of any smaller size.

The same induction also gives large islands in common neighborhoods.

\begin{corollary}
\label{cor:common-neighborhood}
For fixed $k\ge4$ and $r,M\ge1$, every sufficiently large finite
planar set with no $k$ collinear points contains an $r$-clique
whose common neighborhood contains an $M$-point island of the
original set.
\end{corollary}

\begin{proof}
The $r=1$~case is Theorem~\ref{thm:island}. For $r>1$, use that
theorem to find a point seeing an island large enough to apply
induction inside it. Adjoin this point to the $(r-1)$-clique.
The smaller island remains an island of the original set and is
seen by every point of the enlarged clique.
\end{proof}

\subsection{Outline of the proof}
\label{subsec:outline}

Suppose Theorem~\ref{thm:island} fails for fixed $k,M$.
In each of the resulting $n$-point sets $P$, cut any island $W$
by parallel lines into $M$-point islands and a possible remainder.
Each $p$ outside $W$ fails to see at least one point in each
full block. This gives the \emph{island bound}
\[
  \#\bigl\{q\in W:p\text{ does not see }q\bigr\}
    \ge\bigl\lfloor\lvert W\rvert/M\bigr\rfloor
  \qquad (p\in P\setminus W).
\]
Applied across a line dividing $P$ nearly in half, this gives
quadratically many collinear triples. The key step in
Section~\ref{sec:visibility} is to apply the bound again
\emph{from a blocker}. If $r$ blocks $p$ from seeing $q\in W$,
the points of $W$ strictly between $r$ and $q$ in the order by
first coordinate form an island excluding $r$. By interpolation on both
sets of segments we show that if $P$ lies strictly on one side of
a line at distinct distances from it, a fixed fraction of them
lie in $[d,2d]$ for some $d>0$.

In Section~\ref{sec:weak-limits} we give each point mass $1/n$
and take limits. A point of positive mass is an \emph{atom}.
In Lemma~\ref{lem:mass-on-line} we count blockers for the last
time, applying the island bound from points just outside a thin
strip to short pieces of it. In a bounded planar limit, we find
that a line carrying positive mass apart from the atoms carries
all the mass. We deduce that every
limiting distribution of a bounded affine coordinate is either
purely atomic or atomless.

Where can the collinear triples lie? Section~\ref{sec:three-strips}
shows that only $o(n^2)$ can meet three parallel strips whose
widths are negligible compared with their pairwise separations.
Rescaling two strips at a time, we use Lemma~\ref{lem:mass-on-line}
to show that suitably weighted heights have purely atomic
limiting distributions. Near the supremum of the normalized
triple count, collinearity would then force most points in each
strip closer to a common line than our choice of scale allows.

In Section~\ref{sec:blocks} we order $P$ by one coordinate and
rescale consecutive blocks to span $[0,1]$. If all large blocks
had only purely atomic limits, the distance estimate would give
three such strips meeting $\Omega(n^2)$ triples. Thus some block
of size $\Omega(n)$ has an atomless limit after rescaling. If the
original limit had two atoms, a visibility-preserving projective
map could expand such a block near one and retain the other.
This would give both an atom and a nonatomic part, a contradiction.

A gap in the support of a limiting coordinate distribution would
give two atoms by retaining equal numbers of points near its
ends and all intervening points. In Section~\ref{sec:ellipses}
we use this observation even for growing islands of size $o(n)$.
If all points on the less populated side of a strip of width $w$
lie within $5w/2$ of it, their number is $O(1+N_0)$, where $N_0$
counts the points in the strip.

The absence of gaps also yields a planar limit whose support is
convex with nonempty interior. We rescale about an interior point
and give each point mass $1$. In narrow cones the strip bound
gives a counting estimate that passes to the limit. The resulting
infinite locally finite counting measure $\xi$ satisfies
$\xi(2E)\le D\bigl(1+\xi(E)\bigr)$ for every ellipse $E$ and its
concentric double $2E$.

In Section~\ref{sec:completion} we cover any segment by the double
of a thin empty ellipse, so every line has mass at most $D$.
Among all such measures for fixed $D$, choose one with a line
of largest possible mass $m$. By affine rescaling we contract its
points to one while retaining a second point in the limit. Counting
multiplicities, the line through the two points has mass at least
$m+1$, a contradiction.

\subsection{Prior work}
\label{subsec:previous-work}

Write $n=\lvert P\rvert$. Throughout, the $(k,\ell)$~case of
Theorem~\ref{thm:main} asks for $k$ collinear points or $\ell$
pairwise visible points. We give the line size first, following
Green \cite[Problem~70]{Green} and Cambie \cite{Cambie}. The
papers \cite{BDIMS,Bonnet,KPW} give the clique size first.

\subsubsection{Empty polygons and islands}
K\'ara, P\'or, and Wood \cite[Theorems~1 and~2]{KPW} proved
the $(k,\ell)$~case for $\ell\le4$. Abel et al.~\cite{Abel}
credit Addario-Berry et al.~\cite{Addario} with the $(4,5)$~case.
Abel et al.~proved the $(k,5)$~case for every $k$ by finding an
empty pentagon whose vertices form a five-point island in strictly
convex position. In particular, any four of the vertices form an
island seen by the fifth, giving Theorem~\ref{thm:island} for $M=4$.
Bar\'at et al.~\cite{Barat} showed that $328k^2$ points suffice,
the optimal order for the empty-pentagon conclusion.

Horton \cite{Horton} constructed arbitrarily large sets in general
position with no empty heptagon. Even if we drop the requirement of
convex position, we cannot in general insist that the points of $W$
in Theorem~\ref{thm:island} be pairwise visible. Leuchtner, Nicol\'as,
and Suk \cite[Theorem~2]{LNS} replaced each point of a Horton set
by three nearby collinear points. Their sets have no four collinear
points and no island of thirteen pairwise visible points.

\subsubsection{Convex layers}
The proofs in \cite{Abel,Barat} use successive convex layers. In
\cite{Abel}, for example, the absence of an empty pentagon forces
alignments between endpoints of edges on consecutive layers. Let
$d$ be the number of rounds required to exhaust $P$ by successively
deleting all extreme points. For a set of clique number $q\ge2$,
Yu \cite{Yu,Yu2} obtains
\[
  n\le \min\biggl\{
    \mathrm{e}\,q\exp\Bigl(\sqrt{2(q+1)d}\Bigr),
    C_q\exp\Bigl(\sqrt{2\beta_q d}\Bigr)
  \biggr\},
  \qquad \beta_q<q,
\]
with explicit constants. In particular, if $d=o\bigl((\log n)^2\bigr)$,
the clique number tends to infinity without any restriction on
collinearity. Yu weights blocked chords by the reciprocal of the
gap between their indices in a cyclic listing of the extreme points.
In \cite{Yu2} he also uses the fact that the graph induced by the
neighbors of any one blocker has clique number at most $q-1$. A
related idea in Lemma~\ref{lem:dyadic-distances} is to use the
blocker of one segment as the endpoint of a second family of
blocked segments.

\subsubsection{Edge counts and colorings}
P\'or and Wood \cite{PW} explain why a lower bound on the total
number of visibility edges alone cannot yield the conjecture by
Tur\'an's theorem. Recent proofs of the $(4,6)$~case exploit the
distribution of edges within islands. When no four points are
collinear, each blocked pair has a unique blocker, which sees
both endpoints. Bonnet \cite{Bonnet} combines this observation
with harmonic weights in the order obtained by projecting onto
a line, graph stability, and a theorem of Hujter and
Kisfaludi-Bak \cite{HK} excluding proper $5$-colorings of the
visibility graphs of large sets with no four collinear points.
Cambie \cite{Cambie} proves the $(4,6)$~case for $n\ge880$ by
comparing counts in four regions and in unions of adjacent
regions, using \cite{HK} and the empty-hexagon theorem of Heule
and Scheucher \cite{HS}. Without a bound on collinearity,
Pfender \cite{Pfender} constructs visibility graphs of clique
number $6$ and arbitrarily large chromatic number.

\subsubsection{Subgraphs and common neighbors}
Bhattacharya, Das, Islam, Mohapatra, and Sen \cite{BDIMS} compare
blocks of two different lengths in the order obtained by projecting
the points onto a line. They show that the visibility graph of a
sufficiently large set with no four collinear points contains any
prescribed graph of chromatic number at most $5$, or of chromatic
number $6$ with an edge whose deletion lowers that number.
Their partial result for the $(4,7)$~case gives seven points
with at most one blocked pair. They also find a clique of size
$5$ with arbitrarily many common neighbors \cite[Example~1.6]{BDIMS}.

Corollary~\ref{cor:common-neighborhood} strengthens this last
conclusion. The common neighbors can be chosen to form an island,
and both the clique and the island can have any prescribed size.

\subsubsection{Collinear triples and cubic curves}
As Green \cite[Problem~70]{Green} observes, if there is no
$\ell$-clique, Tur\'an's theorem gives quadratically many blocked
pairs and hence at least quadratically many collinear triples.
Under bounded collinearity, do quadratically many triples force a
positive fraction of the points to lie on a cubic? Green's
Problem~69 \cite{Green} asks this in terms of ordered pairs whose
\emph{line} contains a third point. That point need not lie on the
segment. Passing to unordered pairs divides the count by~$2$.
A line with $j\ge3$ points contributes $\binom{j}{2}$ such pairs
and $\binom{j}{3}$ triples, or $(j-2)/3$ triples per pair. Thus
the two counts are comparable under bounded collinearity.
Elekes and Szab\'o \cite[Theorem~2.2]{ES} prove that if the points
already lie on an irreducible real plane curve of bounded degree
and determine quadratically many distinct lines containing at least
three points, then the curve is a cubic for sufficiently large $n$.
See also Solymosi \cite{Solymosi} for results under additional
hypotheses.

A line containing exactly two points of $P$ is \emph{ordinary}.
If $P$ determines only $O(n)$ ordinary lines, Green and Tao
\cite[Theorem~1.5]{GT} place all but $O(1)$ points on a possibly
reducible cubic for sufficiently large $n$. Sarkar \cite{Sarkar}
uses this theorem to find a clique of linear size under bounded
collinearity. He also proves the conjecture for sets on an
irreducible real algebraic curve of bounded degree, allowing a
sufficiently small proportion of exceptions. His argument combines
the theorem of Elekes and Szab\'o on triple lines \cite{ES} with an
analysis of blockers on and off a cubic.

From a sufficiently large set with no $k$ collinear points and no
$\ell$-clique, Sarkar \cite[Proposition~11.1]{Sarkar} extracts a
subset of size proportional to $n$. Each point of this subset lies
on linearly many lines containing at least two other points of the
subset. Even if a cubic contains a positive fraction of this subset,
points off the curve may still block pairs on it. Sarkar
\cite[Conjecture~11.5]{Sarkar} proposes a strengthening of the
cubic conjecture that accounts for these blockers.

Our proof uses no structural theorem about cubic curves. We use
a consequence of the failure of the island conclusion that specifies
\emph{which pairs} must be blocked. For any point $p$ and any
sufficiently large island not containing $p$, a fixed proportion of
the pairs joining $p$ to that island must be blocked. The example
at the end of Section~\ref{sec:three-strips} shows that even
linearly many collinear triples through each point do not suffice
for our three-strip estimate.

There is still an additive aspect to the proof. P\'or and Wood
\cite[Conjecture~5]{PW} ask for an analogue of Freiman's theorem
for point sets admitting few blockers, and Elekes and Szab\'o
\cite{ESgroups,ES} study how a group law can account for many
solutions of an algebraic relation. In our setting, an additive
relation arises locally from the collinearity determinant, for
triples with one point in each of three narrow parallel strips.

\subsubsection{Infinite point sets and compactness}
\label{subsubsec:infinite-sets}
Theorem~\ref{thm:main} extends at once to infinite locally finite
sets: disks of increasing radius about the origin cut out finite
islands of unbounded size, and visibility on each island agrees
with visibility in the full set.

Without local finiteness, even the $(4,3)$~case fails. P\'or and Wood
\cite[Theorem~1]{PWinf} construct a countably infinite set with no
four collinear points and no three pairwise visible points. It follows
from the latter property that every nondegenerate triangle spanned
by the set contains infinitely many of its points. Indeed, if such a
triangle contained only finitely many, then choose three of them
spanning a triangle of least positive area. Some side has a blocker,
which lies in the original triangle. Joining it to the opposite vertex
gives a triangle of smaller positive area. Thus every finite island of
their set is collinear.

As P\'or and Wood observe, their construction illustrates an obstacle
to a compactness proof---namely, that a pair visible at a finite stage
may be blocked by a point added later. Almost every pair among the first
$n$ points is visible at stage $n$, but only a vanishing fraction
of those pairs are visible in the full set
(Section~\ref{subsec:counting}). Our proof gets around this obstruction
by using visibility only in finite sets. What passes to the limit is an
inequality comparing the number of points in an ellipse with the number
in its double (Section~\ref{subsec:ellipse-counts}).

\section{Visibility, affine coordinates, and projective transformations}
\label{sec:visibility}

Fix $k\ge4$ and $M\ge1$ for the rest of the paper. Write
$\cF=\cF_{k,M}$ for the family of finite planar point sets $P$
satisfying both of the following conditions.
\begin{enumerate}
  \item No line contains $k$ points of $P$.
  \item For every $M$-point island $W$ of $P$ and every
    $p\in P\setminus W$, some pair $p,q$ with $q\in W$ is blocked.
\end{enumerate}
Our task is to bound $\lvert P\rvert$ for $P\in\cF$. Since an island inherits
visibility and each of its islands is an island of $P$, the family
$\cF$ is closed under passage to islands.

\subsection{Affine coordinates and strips}
\label{subsec:coordinates}

An \emph{affine coordinate} on the plane is a function
\[
  x(p)=\langle v,p\rangle+c,
  \qquad v\in\R^2\setminus\{0\},\quad c\in\R.
\]
Geometrically, $x(p)/\lVert v\rVert$ is the signed distance of $p$ from
the line $x=0$, positive on the side toward which $v$ points.
Thus recording $x$ amounts to orthogonally projecting onto an axis
parallel to $v$ and choosing an origin and a unit on that axis.
We keep the points in the plane when we record their coordinates.
In particular, visibility always refers to the planar set.

For an interval $I$, the points with $x(p)\in I$ form an island,
since $x^{-1}(I)$ is convex. In particular, $a\le x\le b$
specifies a strip of width $(b-a)/\lVert v\rVert$ when $a<b$. If $x$ takes
distinct values on $P$, every consecutive block in the order by $x$
is such an island. One can always choose such an $x$ by avoiding
the finitely many directions perpendicular to a line through two
points of $P$.

Two affine coordinates $x,y$ form a coordinate system if their
linear parts are linearly independent. The map $p\mapsto\bigl(x(p),y(p)\bigr)$
is then an invertible affine map. It preserves segments and convex
hulls, so it preserves visibility, islands, and membership in $\cF$.

\subsection{Counting blocked pairs}
\label{subsec:counting}

Put $K=k-3$. We use two observations for $P\in\cF$.

\begin{enumerate}
  \item \label{item:island-bound}
    \emph{Island bound.} If $W$ is an island and $p\in P\setminus W$,
    then at least $\bigl\lfloor\lvert W\rvert/M\bigr\rfloor$ points
    of $W$ are not visible from $p$. Indeed, order $W$ by an affine
    coordinate taking distinct values and partition it into consecutive
    blocks of $M$ points, with a possible remainder. Each full block is
    an island and contains at least one point not visible from $p$.
  \item \label{item:pair-bound}
    \emph{Pair bound.} A pair of distinct points of $P$ belongs to
    at most $K$ collinear triples of distinct points, since its line
    contains at most $k-1$ points of $P$.
\end{enumerate}

The first observation uses restriction to strips as in
\cite{BDIMS,Bonnet} and to more general islands as in \cite{Cambie}.
We use the standard asymptotic notation $O$, $o$, and $\Omega$,
with $n=\lvert P\rvert$. In particular, $f=\Omega(g)$ means $f\ge cg$ for
all large $n$, with $c>0$ depending on $k$, $M$, and other fixed
parameters. Coordinates may vary with $n$.

Every sufficiently large $P\in\cF$ determines $\Omega(n^2)$
collinear triples. Split $P$ into two nearly equal parts by a
line missing $P$. By the island bound, each point in one part is
blocked from seeing at least a fraction $1/(2M)$ of the other.
Choose any one blocker per pair. This gives distinct triples,
since the extreme points of a triple recover the pair.

\begin{example}
We can quantify the effect of deleting blockers
(Figure~\ref{fig:island}) in the construction of P\'or and
Wood \cite{PWinf}. For $n\ge3$, the number of visible pairs among
their first $n$ points is
\[
  \binom{n}{2}-(n-3)\quad\text{at stage }n,
  \qquad
  2(n-3)\quad\text{in the full set.}
\]
They start with three noncollinear points. At each step they
insert a blocker between the two points on an ordinary line,
avoiding all other lines determined by earlier points. This adds
one collinear triple and blocks one pair, giving the first count.

To see which pairs stay visible, number the points in order of
insertion. Among pairs $i<j$ determining ordinary lines, P\'or and
Wood choose the least $(j,i)$ in lexicographic order. Only finitely
many pairs precede any given pair, and each can be chosen at most
once. An ordinary line stays ordinary until chosen, so every
such pair is eventually blocked. On each of the $n-3$ lines
already containing three points, the two consecutive pairs remain
visible since no fourth point is ever added.

In fact, \emph{every} $n$-point subset of their set with $n\ge4$
determines at most $n-3$ collinear triples. In insertion order,
each point completes at most one triple. The first two points
of the subset and the first point off their line complete none.
Thus the quadratic lower bound above excludes all sufficiently
large finite subsets from $\cF$.
\end{example}

\subsection{Projective transformations}
\label{subsec:projective}

We also need to transform the entire planar set. Up to affine
changes of coordinates, all the projective transformations in
the proof reduce to the map
\[
  J(x,y)=\left(\frac{1}{x},\frac{y}{x}\right)
  \qquad (x>0).
\]
In homogeneous coordinates $J$ interchanges the first and last
entries, taking $[x:y:1]$ to $[1:y:x]$. To see why $y$ must
also change, consider the line $y=ax+b$. In the new coordinates
$(X,Y)=J(x,y)$ its equation is $Y=a+bX$. Changing $x$ alone
would give $y=a/X+b$, generally a curve.

For visibility it is essential that the whole segment stay in
$x>0$. For $p,q$ in this half-plane and $0\le t\le1$,
\[
  J\bigl((1-t)p+tq\bigr)=(1-\theta)J(p)+\theta J(q),
  \qquad
  \theta=\frac{t\,x(q)}{(1-t)x(p)+t\,x(q)}.
\]
As $t$ increases from $0$ to $1$, so does $\theta$. Thus $J$
preserves betweenness and maps segments onto segments. Since $J$
is its own inverse, it preserves visibility, convexity, islands,
and membership in $\cF$ in both directions on this half-plane.

\begin{figure}[tbp]
  \centering
  \begin{tikzpicture}[font=\small,>=Stealth]
    \begin{scope}[x=1.10cm,y=1.12cm]
      \fill[deepblue!9] (1,0) rectangle (2,2.45);
      \draw[black!60,->] (0,0)--(4.64,0) node[right] {$x$};
      \draw[black!60,->] (0,0)--(0,2.53) node[above] {$y$};
      \draw[deepblue,thick] (1,2)--(4,.8);
      \foreach \a/\b/\pt in {1/2/p,2/1.6/r,4/.8/q}{
        \draw[black!55,densely dashed] (\a,0)--(\a,\b);
        \node[below] at (\a,0) {$\a$};
        \fill (\a,\b) circle (1.8pt) node[above right=1pt] {$\pt$};
      }
    \end{scope}
    \draw[->,semithick] (5.7,1.31)--(6.9,1.31)
      node[midway,above] {$J$};
    \begin{scope}[shift={(7.55,0)},x=4.05cm,y=1.12cm]
      \fill[deepblue!9] (.5,0) rectangle (1,2.45);
      \draw[black!60,->] (0,0)--(1.24,0) node[right] {$1/x$};
      \draw[black!60,->] (0,0)--(0,2.53) node[above] {$y/x$};
      \draw[deepblue,thick] (.25,.2)--(1,2);
      \foreach \a/\b/\pt in {.25/.2/q,.5/.8/r,1/2/p}{
        \draw[black!55,densely dashed] (\a,0)--(\a,\b);
        \fill (\a,\b) circle (1.8pt) node[above left=1pt] {$J(\pt)$};
      }
      \foreach \a/\b in {.25/{1/4},.5/{1/2},1/1}
        \node[below] at (\a,0) {$\b$};
    \end{scope}
  \end{tikzpicture}
  \caption{The transformation $J$ reverses the horizontal order and
    takes the shaded strip $1\le x\le2$ to $1/2\le1/x\le1$.
    The point $J(r)$ blocks $J(p),J(q)$. The dashed segments indicate
    the first coordinates before and after the transformation.}
  \label{fig:reciprocal}
\end{figure}

The map $J$ reverses the order by first coordinate
(Figure~\ref{fig:reciprocal}). We also need a map that preserves
this order. For $d>0$ and $x>-d$ put
\[
  \Psi_d(x,y)=\left(\frac{x}{x+d},\frac{y}{x+d}\right).
\]
Since $x+d>0$, we may put $(X,Y)=J(x+d,y)$. Then
$\Psi_d(x,y)=(1-dX,Y)$. The first coordinate maps $[0,d]$ onto
$[0,1/2]$ and $[0,\infty)$ onto $[0,1)$. Thus even as $d\to0$
the small interval expands to a fixed interval while the entire
half-line has bounded image in the first coordinate.

\subsection{Distances to a line}
\label{subsec:distances}

Choose a line with all the points of $P\in\cF$ strictly on one
side and at distinct distances from it. The largest distance may
be arbitrarily large compared with the smallest. Nevertheless, a
fixed fraction of the distances lie within a factor of $2$ of one
another.

\begin{lemma}
\label{lem:dyadic-distances}
There is a constant $c=c(k,M)>0$ with the following property.
Let $P\in\cF$ lie in an open half-plane bounded by a line $L$,
and suppose that the distances from the points of $P$ to $L$
are distinct. Then for some $d>0$,
\[
  \#\bigl\{p\in P:d\le\dist(p,L)\le2d\bigr\}\ge c\lvert P\rvert.
\]
\end{lemma}

\begin{proof}
The empty set satisfies the assertion, so suppose $P$ is nonempty.
Equivalently, we may use the values of any affine coordinate $x$
that takes distinct, strictly positive values on $P$. Indeed, these
values are a common multiple of the distances to the line $x=0$.

Suppose the assertion fails. Along a sequence of sets $P\in\cF$
and choices of $x$, every interval $[d,2d]$ contains only $o(n)$
of the $x$-values, uniformly in $d>0$. Necessarily $n\to\infty$,
since some interval contains a point. Label the points in
\emph{decreasing} order $x_1>\cdots>x_n>0$, identifying each
point with its index in this proof. For fixed $R>1$ we can cover
$[d,Rd]$ by $\lceil\log_2 R\rceil$ intervals of the form $[s,2s]$.
Hence
\begin{equation}
  \label{eq:ratio}
  \sup_{d>0}\#\bigl\{i:d\le x_i\le Rd\bigr\}=o(n).
\end{equation}
Complete $x$ to affine coordinates $(x,y)$ and let $y_i$ be the
second coordinate of point $i$. We first rule out two well-separated
groups of $y$-values. We will use this conclusion twice, first in
$(x,y)$ and then in $J(x,y)$.

\proofpart{Separated intervals}
We claim that for fixed $R,\varepsilon>0$ and sufficiently large
$n$, two $y$-intervals separated by a gap $g>0$, each of length at
most $Rg$, cannot both contain at least $\varepsilon n$ points.
This holds uniformly in the choice of the second affine coordinate
$y$ and in the two intervals.

Otherwise, along a subsequence each of the corresponding strips
contains at least $\varepsilon n$ points. Choose a line $x=t$
missing $P$ that divides the points in the first strip as evenly
as possible. In the second strip retain the points on the more
populated side of this line (either in a tie). In the first strip
retain the points on the opposite side. Both resulting sets are
islands. Call them $A,B$, with every index in $A$ smaller than
every index in $B$. After dividing $y$ by $g$, we have
$\lvert A\rvert,\lvert B\rvert=\Omega(n)$ and
\[
  a<b,\qquad 1\le \lvert y_a-y_b\rvert\le C\coloneqq 1+2R
  \qquad (a\in A,\ b\in B).
\]

For each $b\in B$ and each $a\in A$ not visible from $b$, choose
one blocker $j$. By the island bound this gives $\Omega(n^2)$
triples $a<j<b$. At most $Kn\lceil\rho n\rceil$ of them have
fewer than $\rho n$ indices of $A$ strictly between $a$ and $j$
in the $x$-order. Indeed, for a given $j$ the point $a$ must be
among the last $\lceil\rho n\rceil$ points of $A$ before $j$.
Each pair $a,j$ allows at most $K$ choices of $b$. Choose a
sufficiently small fixed $\rho>0$ and discard these triples.

By averaging, choose $b$ that belongs to $\Omega(n)$ of the
remaining triples. Each $j$ occurs at most $K$ times for this
$b$. For each of the $\Omega(n)$ distinct $j$, choose one
$a=a(j)$ giving such a triple. Linear interpolation along the
segment from $b$ to $a$ gives
\begin{equation}
  \label{eq:first-blocker}
  \lvert y_j-y_b\rvert
    =\frac{x_j-x_b}{x_a-x_b}\,\lvert y_a-y_b\rvert
    \le C\,\frac{x_j}{x_a},
\end{equation}
where the inequality uses $x_b>0$.

We now use each blocker $j$ as an endpoint. The points $a'\in A$
with $a<a'<j$ form an island of size at least $\rho n$. For each
such $a'$ not visible from $j$, choose a blocker $m$ as in
Figure~\ref{fig:blockers}. The island bound, summed over $j$,
gives $\Omega(n^2)$ distinct triples $a'<m<j$.

\begin{figure}[tbp]
  \centering
  \begin{tikzpicture}[x=.97cm,y=.90cm,>=Stealth,font=\small]
    \fill[deepblue!7] (-.2,2.42) rectangle (11,3.57);
    \fill[deepteal!9] (-.2,-.04) rectangle (11,.73);
    \node[deepblue,anchor=west] at (-.03,2.98) {strip for $A$};
    \node[deepteal,anchor=east] at (10.86,.38) {strip for $B$};
    \coordinate (b) at (.04,.35);
    \coordinate (a) at (10.4,2.82);
    \coordinate (j) at ($(b)!.043!(a)$);
    \coordinate (ap) at (7.05,3.04);
    \coordinate (m) at ($(j)!.665!(ap)$);
    \draw[deepblue,very thick] (b)--(a);
    \draw[deepteal,very thick,densely dashed] (j)--(ap);
    \foreach \pt in {a,b,j,ap,m} \fill (\pt) circle (1.85pt);
    \node[below] at (b) {$b$};
    \node[above=1pt] at (j) {$j$};
    \node[above left] at (m) {$m$};
    \node[above] at (ap) {$a'$};
    \node[above] at (a) {$a$};
    \draw[->,thin] (2.45,-.31)--(8.2,-.31) node[right] {$x$};
  \end{tikzpicture}
  \caption{Two applications of the island bound. First fix $b$ and
    choose a blocker $j$ of $a,b$. Then fix $j$ and choose a blocker
    $m$ of $a',j$. The indices increase to the left.}
  \label{fig:blockers}
\end{figure}

Discard triples with $x_m<4Cx_j$. For each $j$, only $o(n)$
indices $m<j$ satisfy this inequality by \eqref{eq:ratio}, and
each pair $m,j$ allows at most $K$ choices of $a'$. Thus we
discard only $o(n^2)$ triples. In every remaining triple put
$\theta=(x_m-x_j)/(x_{a'}-x_j)$. Then
\[
  \frac{3}{4}\,\frac{x_m}{x_{a'}}\le\theta\le\frac{x_m}{x_{a'}},
  \qquad
  \lvert y_j-y_b\rvert\le C\,\frac{x_j}{x_a}
              \le\frac{1}{4}\,\frac{x_m}{x_{a'}},
\]
by \eqref{eq:first-blocker}, $x_{a'}<x_a$, and $x_m\ge4Cx_j$.
In the identity
\[
  y_m-y_b=\theta(y_{a'}-y_b)+(1-\theta)(y_j-y_b)
\]
the first term has magnitude at least $3x_m/(4x_{a'})$ and the
second at most $x_m/(4x_{a'})$. Hence
\begin{equation}
  \label{eq:second-blocker}
  \frac{1}{2}\,\frac{x_m}{x_{a'}}
    \le \lvert y_m-y_b\rvert
    \le \biggl(C+\frac{1}{4}\biggr)\,\frac{x_m}{x_{a'}}.
\end{equation}
For fixed $b$ and $m$, \eqref{eq:second-blocker} confines
$x_{a'}$ to the interval
\[
  \left[
    \frac{x_m}{2\lvert y_m-y_b\rvert},
    \frac{(C+1/4)x_m}{\lvert y_m-y_b\rvert}
  \right].
\]
The ratio of its endpoints is $2C+1/2$, so \eqref{eq:ratio}
leaves only $o(n)$ choices of $a'$ for each $m$. Each pair
$m,a'$ allows at most $K$ choices of $j$. This gives only
$o(n^2)$ triples in all, a contradiction.

\proofpart{Reversing the order}
We call a collinear triple $i<j<h$ \textit{exceptional} if
$x_j>x_i/16$ or $x_h>x_j/16$. Either test selects $o(n^2)$
pairs by \eqref{eq:ratio}. Each pair occurs in at most $K$
triples. If $E_h$ counts the exceptional triples containing $h$
in any position, then $\sum_h E_h=o(n^2)$.

By averaging choose $p$ in the first quarter of the order and $q$
in the last quarter with $E_p,E_q=o(n)$. Restrict to the island of
ranks $p$ through $q$, keeping the original labels. Its size is
$\Omega(n)$, so \eqref{eq:ratio} continues to hold and the claim
about separated intervals applies to this island as well.
Replace $y$ by $y-L(x)$, where $y=L(x)$ is the line through
$p,q$. This affine change leaves all $x_i$ unchanged and makes
$y_p=y_q=0$.

We first show that within this island
\begin{equation}
  \label{eq:magnitudes}
  \sup_{d>0}\#\bigl\{i:d\le \lvert y_i\rvert\le2d\bigr\}=o(n).
\end{equation}
Otherwise, after reflection if necessary, some interval $[d,2d]$
contains $\Omega(n)$ heights along a subsequence.
By the island bound, $\Omega(n)$ points $i$ in this strip are
not visible from $q$. For each of them choose a blocker $j$.
All but $o(n)$ of these triples are nonexceptional since
$E_q=o(n)$. For each nonexceptional triple $i<j<q$ we have
\[
  \lvert y_j\rvert
    =\frac{x_j-x_q}{x_i-x_q}\,\lvert y_i\rvert
    \le\frac{x_j}{x_i}\,\lvert y_i\rvert
    \le d/8.
\]
Each pair $j,q$ allows at most $K$ choices of $i$. Thus both
$[-d/8,d/8]$ and $[d,2d]$ contain $\Omega(n)$ heights,
contradicting the claim about separated intervals.

For each $h$ with $y_h\ne0$ consider the island
\[
  W_h=\bigl\{i:p\le i<h,\ \lvert y_i\rvert\le4\lvert y_h\rvert\bigr\}.
\]
For each $i\in W_h$ not visible from $h$, choose a blocker $j$.
If $i<j<h$ is nonexceptional, then
\[
  \lvert y_j-y_h\rvert\le (x_j/x_i)\lvert y_i-y_h\rvert\le 5\lvert y_h\rvert/16.
\]
In particular
$\lvert y_h\rvert/2\le \lvert y_j\rvert\le2\lvert y_h\rvert$. Splitting
this interval at $\lvert y_h\rvert$ and applying \eqref{eq:magnitudes} to
each part leaves $o(n)$ possible blockers uniformly in $h$, each
accounting for at most $K$ choices of $i$. By the island bound,
$\bigl\lfloor\lvert W_h\rvert/M\bigr\rfloor\le E_h+o(n)$ uniformly in $h$.
Summing and using $\sum_h E_h=o(n^2)$ gives
$\sum_{h:y_h\ne0}\lvert W_h\rvert=o(n^2)$. There are at most $k-1$ indices
with $y_h=0$. Thus all but $o(n^2)$ pairs $j<h$ satisfy
\begin{equation}
  \label{eq:forward}
  \lvert y_j\rvert>4\lvert y_h\rvert.
\end{equation}

Now apply $J$ to the entire island of indices $p,\ldots,q$
(Figure~\ref{fig:reciprocal}). Write $x'_i=1/x_i$ and
$y'_i=y_i/x_i$. In decreasing order of $x'$ the indices run
from $q$ to $p$. For every $R>1$,
\[
  d\le x'_i\le Rd
  \quad\Longleftrightarrow\quad
  1/(Rd)\le x_i\le1/d,
\]
so \eqref{eq:ratio} is unchanged. For a triple with original
indices $i<j<h$, the ratios $x'_j/x'_h$ and $x'_i/x'_j$ are
$x_h/x_j$ and $x_j/x_i$. Thus exactly the same triples are
exceptional. The last point is now $p$, with $y'_p=0$ and
$E_p=o(n)$. Since the image belongs to $\cF$, we can repeat
the argument from \eqref{eq:magnitudes} through \eqref{eq:forward}.
It gives $\lvert y'_j\rvert>4\lvert y'_i\rvert$ for all but $o(n^2)$
pairs $i<j$ in the original order, or equivalently
\begin{equation}
  \label{eq:reverse}
  \lvert y_j\rvert/x_j>4\lvert y_i\rvert/x_i.
\end{equation}
A collinear triple $i<j<h$ cannot satisfy both \eqref{eq:forward}
for $j,h$ and \eqref{eq:reverse} for $i,j$, since interpolation
would give
\[
  \lvert y_j\rvert\le (x_j/x_i)\lvert y_i\rvert+\lvert y_h\rvert
    <\tfrac{1}{4}\,\lvert y_j\rvert+\tfrac{1}{4}\,\lvert y_j\rvert
    =\tfrac{1}{2}\,\lvert y_j\rvert.
\]
Each failing pair accounts for at most $K$ triples. This leaves
only $o(n^2)$ triples in an island of size $\Omega(n)$, contrary
to Section~\ref{subsec:counting}.
\end{proof}

\section{Weak limits of the coordinate distributions}
\label{sec:weak-limits}

We next study how the points of $P\in\cF$ can accumulate as
$n=\lvert P\rvert$ tends to infinity. We will show that if a positive fraction
accumulates at a single value of a bounded coordinate, the entire
limiting distribution is purely atomic
(Lemma~\ref{lem:marginal-dichotomy}). The main step is a planar
statement about mass on a line (Lemma~\ref{lem:mass-on-line}).

\subsection{Empirical measures}

Write $\delta_z$ for the unit point mass at $z$. For each nonempty
finite $P$ and affine coordinate $x$, consider two probability
measures,
\[
  \mu_P=\frac{1}{\lvert P\rvert}\sum_{p\in P}\delta_p,
  \qquad
  x_\#\mu_P=\frac{1}{\lvert P\rvert}\sum_{p\in P}\delta_{x(p)}.
\]
The first records points in the plane. The second records just
their $x$-coordinates, with repetitions. More generally, for a
measurable map $f$, the pushforward $f_\#\mu$ assigns mass
$\mu\bigl(f^{-1}(B)\bigr)$ to $B$. In coordinates $(x,y)$ we also write
$\mu_x=x_\#\mu$ for the first marginal of $\mu$.

We consider sequences $P_n\in\cF$ with $\lvert P_n\rvert=n\to\infty$.
We allow $n$ to run through a subsequence of integers and often
suppress it in $P_n$ and in the choice of coordinates.
When we say the $x$-coordinates are bounded, all the values
$x(p)$ for all $n$ lie in one compact interval. A projective
transformation is always applied to the finite set before we
take its empirical measure or pass to a limit.

Write $\supp\mu$ for the support of a measure and $\mu\vert_B$ for
its restriction to $B$, without renormalization. Thus for an island
$W=P\cap B$ with $W\ne\varnothing$,
$\mu_P\vert_B=\bigl(\lvert W\rvert/\lvert P\rvert\bigr)\mu_W$. An
\emph{atom} is a point of positive mass. The \emph{nonatomic part}
$\mu_{\na}$ is the restriction of $\mu$ to the complement of its atoms. A
measure is \emph{atomless} if it has no atoms and \emph{purely atomic} if
$\mu_{\na}=0$.
Write $B(p,r)$ and $\overline{B}(p,r)$ for the open and closed
disks of center $p$ and radius $r$.

For an unbounded second coordinate we use the extended real line
$\clR=[-\infty,+\infty]$ with its order topology. This
compactification records $y\to+\infty$ and $y\to-\infty$
separately. Both would give the same point at infinity in the
projective plane when $x$ stays bounded.

On a compact metric space, weak convergence of finite measures
means convergence of integrals of all continuous functions.
We repeatedly use the Portmanteau theorem. If $\mu_n$ converges
weakly to $\mu$, then $\mu(G)\le\liminf_n\mu_n(G)$ for every open
$G$ and $\mu(F)\ge\limsup_n\mu_n(F)$ for every closed $F$.
Restrictions converge weakly on sets whose boundaries are null
for the limit. Domination passes to the limit by integration
against nonnegative continuous functions. Products of weakly
convergent measures converge to the product of their limits by the
Stone--Weierstrass theorem applied to finite sums of products of
continuous functions of the separate variables.

\subsection{Mass on a line}

\begin{lemma}
\label{lem:mass-on-line}
Let $P_n\in\cF$ have first coordinates in $[0,1]$, and suppose
$\mu_{P_n}$ converges weakly to $\lambda$ on $[0,1]\times\clR$.
If an affine function $L$ satisfies
$\lambda_{\na}\bigl(\{(x,y):y=L(x)\}\bigr)>0$, then $\lambda$ is supported
on the line $y=L(x)$. In particular it gives no mass to
$y=\pm\infty$. When the sets $P_n$ lie in a fixed compact
rectangle, the conclusion holds for every line, by a change of
affine coordinates.
\end{lemma}

\begin{proof}
Suppose some mass lies off the line. We choose a small set of
points just above a thin strip about the line and count blocked
pairs joining them to points in the strip. A blocker outside
the strip is itself one of the chosen points. A blocker inside it
has first coordinate close to that of the endpoint in the strip.
Both alternatives give too few pairs.

Set $h=y-L(x)$, with $h=\pm\infty$ when $y=\pm\infty$, and
suppose, after reflection if necessary, that $\lambda(h>0)>0$.
Let $\rho$ be the first marginal of $\lambda\vert_{\{h=0\}}$. Since
$x$ is injective on the line, we have $a=\rho_{\na}(\R)>0$.
Choose $0<\delta<\lambda(h>0)/2$ so small that
$K\delta^2<a\delta/(10M)$. Fix $0<\zeta<a\delta/(10KM)$.
There are finitely many disjoint closed intervals $I_j$ with
endpoints null for the full $x$-marginal, $\rho(I_j)<\zeta$ for
each $j$, and $\sum_j\rho(I_j)>a/2$. Indeed, take a compact set
$F$ of $\rho$-mass $>a/2$ avoiding all atoms of $\rho$. Then
$\sup_{z\in F}\rho\bigl([z-r,z+r]\bigr)\to0$ as $r\downarrow0$.
Otherwise a convergent subsequence of centers would give a point
of $F$ all of whose neighborhoods have mass bounded below by the
same positive constant. Partition $[-1,2]$ into sufficiently short
intervals with endpoints null for the full marginal. Keep those
meeting $F$ and trim them slightly, using null endpoints and
losing less than $\rho(F)-a/2$ in total mass.

Take $\varepsilon_n\downarrow0$ sufficiently slowly that the
restrictions of $\mu_{P_n}$ to $\lvert h\rvert\le\varepsilon_n$ converge
weakly to $\lambda\vert_{\{h=0\}}$. To justify the choice, take
$t_j\downarrow0$ with $\lambda\bigl(\lvert h\rvert=t_j\bigr)=0$. For
fixed $j$ the restrictions to $\lvert h\rvert\le t_j$ converge weakly to
the corresponding restriction of $\lambda$. These limiting restrictions
converge in total variation to $\lambda\vert_{\{h=0\}}$. Fix a metric for
weak convergence of measures of mass at most $1$ on $[0,1]\times\clR$.
Choose increasing integers $n_j$ so that for $n\ge n_j$ the
distance between the restrictions for the $j$-th strip is less
than $1/j$, and set $\varepsilon_n=t_j$ for $n_j\le n<n_{j+1}$.
In particular the proportion of points in the shrinking strip
tends to $\rho(\R)$, and the disjoint islands
\[
  W_j=\Bigl\{q\in P_n:
    \bigl\lvert h(q)\bigr\rvert\le\varepsilon_n,\ x(q)\in I_j\Bigr\}
  \quad\text{satisfy}\quad \lvert W_j\rvert/n\to\rho(I_j).
\]

Let $S_n$ consist of the $\lfloor\delta n\rfloor$ points of least
height $h$ among those with $h>\varepsilon_n$, breaking ties
arbitrarily. There are enough such points since $\lambda(h>t)>\delta$
for some fixed $t>0$. All but $o(n)$ points of $S_n$ have
$h>\sqrt{\varepsilon_n}$. Indeed, for every fixed $t>0$ the upper
limit of the proportion of all points with
$\varepsilon_n<h\le\sqrt{\varepsilon_n}$ is at most
$\lambda\bigl(\lvert h\rvert\le t\bigr)-\rho(\R)$, which tends to $0$
as $t\downarrow0$.

For each $p\in S_n$ with $h(p)>\sqrt{\varepsilon_n}$ there are at
least $\sum_j\bigl\lfloor\lvert W_j\rvert/M\bigr\rfloor$ points $q$ in
the union of the islands that are not visible from $p$. As the number of
intervals is fixed, this gives at least
$\bigl(a\delta/(2M)-o(1)\bigr)n^2$ blocked pairs. Choose one blocker $r$
for each pair $p,q$.

If $r$ lies outside the strip, then
$\varepsilon_n<h(r)<h(p)$ since $h(q)\ge-\varepsilon_n$.
Thus $r\in S_n$ regardless of ties. By the pair bound applied
to $p,r$, this accounts for at most $K\delta^2 n^2$ pairs.

For $r$ inside the strip, interpolation gives
\[
  \bigl\lvert x(r)-x(q)\bigr\rvert
    =\frac{h(r)-h(q)}{h(p)-h(q)}\,\bigl\lvert x(p)-x(q)\bigr\rvert
    \le\frac{2\varepsilon_n}{\sqrt{\varepsilon_n}-\varepsilon_n}.
\]
For each $j$ take a closed interval $I'_j$ containing $I_j$ in
its interior. In this second case $q\in W_j$ implies $x(r)\in I'_j$
for large $n$. For each pair $q,r$ there are at most $K$ choices
of $p$. By the closed-set bound for the restricted measures on the
strip, the number of pairs in this case divided by $n^2$ has upper
limit at most $K\sum_j\rho(I_j)\rho(I'_j)$. Shrinking $I'_j$ to
$I_j$ gives $K\sum_j\rho(I_j)^2\le K\zeta$. But
$K\delta^2+K\zeta<a\delta/(2M)$, a contradiction.
\end{proof}

\begin{lemma}
\label{lem:planar-atom}
Suppose $P_n\in\cF$ lie in a fixed compact rectangle and
$\mu_{P_n}$ converges weakly to $\mu$. If $\mu_{\na}\ne0$, then
either $\mu$ is supported on a line or $\mu$ is atomless.
\end{lemma}

\begin{proof}
Suppose $\mu$ is supported on no line and has an atom, which
we take at the origin. By Lemma~\ref{lem:mass-on-line}, $\mu_{\na}$
gives mass $0$ to every line. Orient the axes so that
$\mu_{\na}\bigl(\{x>0\}\bigr)>0$. For some $c,C>0$ the region
\[
  B=\bigl\{(x,y):x>c,\ \lvert y\rvert<Cx\bigr\}
\]
satisfies $\mu_{\na}(B)>0$, since such regions exhaust the open
half-plane as $c\downarrow0$ and $C\uparrow\infty$. Choose $c,C$
so that $\mu(\partial B)=0$.

We will use $\Psi_u$ from Section~\ref{subsec:projective} to send
the mass in $B$ toward a vertical line while keeping the atom
near the origin. Choose $u=u_n\downarrow0$ sufficiently slowly that
$\mu_{P_n}\bigl(\overline{B}(0,u^2)\bigr)\ge\mu\bigl(\{0\}\bigr)/2$ for
all large $n$. This follows by applying the open-set inequality to a
sequence of fixed disks shrinking to the origin. Restrict to the island
\[
  x\ge-u/2,\qquad \lvert y\rvert\le C(x+u)
\]
and apply the projective transformation
\[
  (X,Y)=\Psi_u(x,y)
    =\left(\frac{x}{x+u},\frac{y}{x+u}\right).
\]
The denominator is at least $u/2$, and the image is contained in
$[-1,1]\times[-C,C]$. For small $u$ the retained region contains
$\overline{B}(0,u^2)$, whose image lies within $O(u)$ of the origin.

It also contains $B$. On $B$ the maps converge uniformly to
$(x,y)\mapsto(1,y/x)$. Since $\mu(\partial B)=0$, the measures
$(\Psi_u)_\#\bigl(\mu_{P_n}\vert_B\bigr)$ converge to the pushforward of
$\mu\vert_B$ by this limiting map. The pushforward of $\mu_{\na}\vert_B$
is atomless, since each level set of $y/x$ lies on a line.

Pass to a subsequence along which the empirical measures of the
transformed islands converge, say to $\lambda$. Each retained
point has weight at least $1/n$ after normalization. Thus $\lambda$
dominates a nonzero atomless measure on $X=1$. This measure gives
mass $0$ to the countable set of atoms of $\lambda$, so
$\lambda_{\na}(X=1)>0$. On the other hand, every fixed closed disk
about the origin eventually contains the image of $\overline{B}(0,u^2)$.
The closed-set inequality, followed by shrinking the disk, gives
$\lambda\bigl(\{0\}\bigr)\ge\mu\bigl(\{0\}\bigr)/2$.
Lemma~\ref{lem:mass-on-line} would put all of $\lambda$ on $X=1$, a
contradiction.
\end{proof}

\subsection{Point masses in one coordinate}

\begin{lemma}
\label{lem:marginal-dichotomy}
Let $P_n\in\cF$ and let $x$ be an affine coordinate, possibly
depending on $n$, with all values in a fixed bounded interval.
Every weak limit $\nu$ of $x_\#\mu_{P_n}$ is purely atomic or
atomless. If $\nu_{\na}\ne0$, there are islands of size $\Omega(n)$
which, in suitable affine coordinates and along a subsequence,
lie in a fixed compact rectangle and have empirical measures
converging to a probability measure giving mass $0$ to every line.
\end{lemma}

\begin{proof}
Pass to a subsequence along which $x_\#\mu_{P_n}$ converges
to $\nu$. By rescaling $x$ and $\nu$ together we may assume
that $x$ takes values in $[0,1]$. Suppose
$a=\nu_{\na}\bigl([0,1]\bigr)>0$ and fix $0<\delta<a/2$. If $\nu$ has an
atom, choose one of mass $b$ and require also $\delta<b$.

Complete $x$ to affine coordinates $(x,y)$. Among the strips
$\bigl\lvert y-L(x)\bigr\rvert\le H$ containing at least
$\bigl\lceil(1-\delta)n\bigr\rceil$ points, with $L$ affine, choose one
minimizing the vertical half-width $H$. For large $n$ each candidate
subset has two distinct $x$-values, since each vertical line holds at
most $k-1$
points. The constraints at two such points bound the coefficients
of $L$ on any fixed sublevel set of $H$. There are finitely many
candidate subsets and none lies on a line, so the minimum exists
and is positive.

Apply the affine change $(x,y)\mapsto(x,Y)$, where
$Y=\bigl(y-L(x)\bigr)/H$. Write $P'_n$ for the image of $P_n$ and
$W'_n$ for its intersection with $\lvert Y\rvert\le1$. Along a common
subsequence let
\[
  \mu_{P'_n}\longrightarrow\lambda,\qquad
  \lvert W'_n\rvert/n\longrightarrow\beta\ge1-\delta,\qquad
  \mu_{W'_n}\longrightarrow\mu.
\]
Here $\lambda$ is a measure on $[0,1]\times\clR$, whereas $\mu$
is supported on $[0,1]\times[-1,1]$. Since
$\bigl(\lvert W'_n\rvert/n\bigr)\mu_{W'_n}\le\mu_{P'_n}$, we have
$\beta\mu\le\lambda$. The map leaves $x$ unchanged, so $\lambda_x=\nu$
and $\beta\mu_x\le\nu$ with a loss of mass at most $\delta$.
On the complement of the atoms of $\nu$, the measure $\beta\mu_x$
therefore has mass at least $a-\delta>0$ and no atoms. Thus both
$\mu_x$ and $\mu$ have nonzero nonatomic parts.

If $\mu_{\na}$ gave positive mass to a line,
Lemma~\ref{lem:mass-on-line} would put all of $\mu$ on it. Since
$\mu_x$ has a nonatomic part, the line is nonvertical. As
$\beta\mu_{\na}\le\lambda$ and $\mu_{\na}$ gives mass $0$ to
the atoms of $\lambda$, the same lemma would put all of $\lambda$
on this line as well. Write it as $Y=G(x)$. For large $n$, the
open strip $\bigl\lvert Y-G(x)\bigr\rvert<1/2$ would then contain more than
$(1-\delta)n$ points. In the original coordinates this strip has
center line $y=L(x)+HG(x)$ and vertical half-width $H/2$,
contrary to minimality.

Thus $\mu_{\na}$ gives mass $0$ to every line. Since
$\mu_{\na}\ne0$, $\mu$ cannot be supported on a line. By
Lemma~\ref{lem:planar-atom}, $\mu$ is atomless, so $\mu=\mu_{\na}$
gives mass $0$ to every line. In particular $\mu_x$ is atomless.
An atom of $\nu$ of mass $b>\delta$ would have positive mass in
$\beta\mu_x$ as well. This proves both assertions.
\end{proof}

\section{Collinear triples in three parallel strips}
\label{sec:three-strips}

Every large $P\in\cF$ determines $\Omega(n^2)$ collinear triples.
We next show that only a negligible proportion can have one point
in each of three prescribed strips whose widths are small compared
with the distances between the strips. We allow arbitrary subsets
of the points in each strip, so the three subsets need not be
islands.

\begin{proposition}
\label{prop:three-strips}
Let $P_n\in\cF$, and let $A_1,A_2,A_3\subseteq P_n$ have sizes
$a_i=\lvert A_i\rvert=\Omega(n)$. Suppose that for some affine coordinate
$x$ the sets $A_i$ lie in strips $\lvert x-X_i\rvert\le r_i$ with distinct
$X_i$ and $r_i\ge0$, where
\begin{equation}
  \label{eq:separation}
  \max_{i\ne j}\frac{r_i}{\lvert X_i-X_j\rvert}\to0.
\end{equation}
The coordinate $x$ and the numbers $X_i,r_i$ may all depend on $n$.
Then the number $e$ of collinear triples with one point in each
$A_i$ is $o(n^2)$.
\end{proposition}

\begin{proof}
Suppose the conclusion fails. The distances between the three
center lines need not be comparable. We account for them by
weighting the vertical distances from a common line differently
in the three strips. We choose this line to make most of these
distances small. If the normalized triple count were close to its
supremum, the weighted distances would concentrate near three
values that allow us to choose a better line.

\proofpart{The extremal quotient}
Call a sequence of configurations satisfying the hypotheses of
the proposition \emph{admissible}. By \eqref{eq:separation} the
three strips are eventually disjoint. For any two different
indices $i,j$ the pair bound gives $e\le Ka_i a_j$. Multiplying
the three bounds gives $e^3\le K^3(a_1a_2a_3)^2$. This suggests
the normalization
\[
  \Lambda=\sup_{\mathcal{S}}\limsup_{n\to\infty}
    \frac{e}{(a_1a_2a_3)^{2/3}},
\]
where $\mathcal{S}$ ranges over admissible sequences. Since we
assumed that $e$ is not $o(n^2)$ along some sequence and the
denominator is at most $n^2$, we have $0<\Lambda\le K$.

Fix $C=(2K/\Lambda)^3$ and $\delta=1/(9C)$. These constants do
not depend on a choice of sequence. For any $1/2<\sigma_0<1$ we
can choose one admissible sequence and pass to a subsequence such
that
\[
  \frac{e}{(a_1a_2a_3)^{2/3}}\longrightarrow\sigma\Lambda,
  \qquad \sigma_0<\sigma\le1,\qquad a_i/n\longrightarrow d_i>0.
\]
All weak limits below are taken along this one sequence. The
$d_i$ may depend on the sequence; in particular, we do not assume
a positive lower bound for them uniform in $\sigma_0$.

Two estimates are uniform in this choice. First, for distinct
$i,j,h$, multiplying $e\le Ka_i a_h$ and $e\le Ka_j a_h$ gives
$e^2\le K^2a_i a_j a_h^2$. Comparing with
$e^3\ge(\Lambda/2)^3(a_i a_j a_h)^2$ for large $n$, we get
\begin{equation}
  \label{eq:pair-domination}
  \frac{K}{e}\le\frac{C}{a_i a_j}.
\end{equation}
Second, suppose $A'_i\subseteq A_i$ with $\lvert A'_i\rvert/a_i\to b_i>0$,
and let $e'$ count the triples with one point in each $A'_i$.
Keeping the ambient sets $P_n$ and strips unchanged gives another
admissible sequence. Its normalized count has limsup at most
$\Lambda$, whence
\begin{equation}
  \label{eq:subclasses}
  \limsup_{n\to\infty}\frac{e'}{e}
    \le \sigma^{-1}(b_1b_2b_3)^{2/3}.
\end{equation}

\proofpart{Weighted heights above a common line}
Complete $x$ to affine coordinates $(x,y)$. For $(i,j,h)$ a cyclic
permutation of $(1,2,3)$ put $w_i=X_j-X_h$. These are the
coefficients of the $y$-coordinates in the collinearity equation
for three points with first coordinates $X_1,X_2,X_3$.
Choose an affine function $L$ minimizing $H$ subject to
\[
  \#\biggl\{p\in A_i:
    \Bigl\lvert w_i\bigl(y(p)-L(x(p))\bigr)\Bigr\rvert\le H\biggr\}
    \ge (1-\delta)a_i
  \qquad (i=1,2,3).
\]
Equivalently, in strip $i$ we allow a vertical deviation
$H/\lvert w_i\rvert$ from the line $y=L(x)$ (Figure~\ref{fig:heights}).
For each choice of subsets to be retained, two points in
different strips have distinct $x$-values. A bound on $H$
therefore bounds both coefficients of $L$. There are only
finitely many choices. Thus the minimum is attained, and it is
positive for large $n$ by bounded collinearity.

For $p\in A_i$ let $Y_i(p)=w_i\bigl(y(p)-L(x(p))\bigr)/H$ be its
normalized signed height. If $(p_1,p_2,p_3)$ is one of the $e$
triples and $x_i=x(p_i)$, linearity of the determinant gives
\begin{equation}
  \label{eq:determinant}
  \sum_{i=1}^3\frac{x_j-x_h}{w_i}\,Y_i(p_i)=0,
  \qquad
  \left\lvert\frac{x_j-x_h}{w_i}-1\right\rvert
    \le\frac{r_j+r_h}{\lvert X_j-X_h\rvert}=o(1),
\end{equation}
with the same cyclic convention. The error bound is uniform for
the coefficients, even when some heights diverge.

\begin{figure}[tbp]
  \centering
  \begin{tikzpicture}[x=1.78cm,y=.88cm,>=Stealth,font=\small]
    \foreach \x/\r in {0/1,2/.66667,6/2}{
      \fill[black!5] (\x-.155,-2.16) rectangle (\x+.155,2.16);
      \fill[deepteal!18] (\x-.155,-\r) rectangle (\x+.155,\r);
      \draw[deepteal,semithick]
        (\x-.155,\r)--(\x+.155,\r) (\x-.155,-\r)--(\x+.155,-\r);
      \draw[black!50,densely dotted] (\x,-2.23)--(\x,2.16);
    }
    \draw[deepteal!80!black,thick] (-.55,0)--(6.52,0)
      node[right] {$y=L(x)$};
    \draw[deepblue,thick] (-.55,.965)--(6.52,-1.156);
    \foreach \x/\h/\i in {0/.8/1,2/.2/2,6/-1/3}{
      \draw[black,very thick] (\x,0)--(\x,\h);
      \fill[deepblue] (\x,\h) circle (2.1pt);
      \node[below] at (\x,-2.20) {$X_{\i}$};
    }
    \node[above right] at (.18,.87) {$p_1$};
    \node[above right] at (2.18,.33) {$p_2$};
    \node[below right] at (6.14,-1.10) {$p_3$};
    \draw[<->,black!65] (5.59,0)--(5.59,2)
      node[midway,left,black] {$H/\lvert w_3\rvert$};
    \draw[black!45,dashed] (5.53,2)--(5.845,2);
  \end{tikzpicture}
  \caption{The three strips in Proposition~\ref{prop:three-strips},
    drawn with $y=L(x)$ horizontal. In strip $i$ the shaded central
    region has vertical half-width $H/\lvert w_i\rvert$. Here the three points
    lie on the center lines $x=X_i$, so their weighted heights sum
    to $0$ exactly. Equation~\eqref{eq:determinant} accounts for
    displacement from these lines.}
  \label{fig:heights}
\end{figure}

Pass to a further subsequence to obtain simultaneous weak limits
under the following two sampling rules.
\begin{center}
  \small
  \begin{tabular}{@{}lll@{}}
    \toprule
    Uniform choice & Quantity recorded & Limiting distribution \\
    \midrule
    Point $p$ in $A_i$ & $Y_i(p)$ & $\alpha_i$ on $\clR$ \\
    Counted triple $(p_1,p_2,p_3)$
      & $\bigl(Y_1(p_1),Y_2(p_2),Y_3(p_3)\bigr)$ & $\eta$ on $\clR^3$ \\
    \bottomrule
  \end{tabular}
\end{center}
The two sampling rules need not agree on individual coordinates.
A point may occur in many triples or in none. Write $\eta_{ij}$
for the marginal of $\eta$ on coordinates $i,j$ and
$\rho_{ij}=\alpha_i\otimes\alpha_j$ for the corresponding product
measure from independent sampling. Before taking limits, each
specified pair of points has probability at most $K/e$ under
triple sampling and exactly $1/(a_i a_j)$ under independent
sampling. Thus \eqref{eq:pair-domination} gives
\begin{equation}
  \label{eq:marginal-domination}
  \eta_{ij}\le C\rho_{ij}.
\end{equation}
Every triple in the support of $\eta$ with finite entries has
sum $0$. Any other triple in the support has at least two infinite
coordinates. Indeed, each support point is approached by sampled
triples along a subsequence, and \eqref{eq:determinant} precludes
just one unbounded summand while the other two stay bounded.

\proofpart{Each $\alpha_i$ is purely atomic}
Fix $i$ and choose a nearest center $X_j$ to $X_i$, passing to a
subsequence so that the index $j$ is fixed. For the remaining
index $h$ we have
\[
  \lvert w_i/w_j\rvert=\frac{\lvert X_j-X_h\rvert}{\lvert X_i-X_h\rvert}\le2.
\]
The heights $Y_i$ and $Y_j$ may use different scales. To apply
Lemma~\ref{lem:mass-on-line}, we need a \emph{single} affine map on
$P_n$. Use the coordinates
\[
  U=\frac{x-X_i}{X_j-X_i},
  \qquad V=\frac{w_i\bigl(y-L(x)\bigr)}{H}.
\]
On $A_i$ we have $U=o(1)$ and $V=Y_i$. On $A_j$ we have
$U=1+o(1)$ and $\lvert V\rvert\le2\lvert Y_j\rvert$.

Intersect the \emph{whole set} $P_n$ with the rectangle
$[-1,2]\times[-R,R]$ in $(U,V)$, for $R>2$ such that
$\alpha_i\bigl(\{-R,R\}\bigr)=0$. For large $n$ the resulting island
contains at least $(1-\delta)a_j$ points of $A_j$.
Any subsequential weak limit of its empirical measures therefore
gives mass at least $(1-\delta)d_j>0$ to the vertical line $U=1$:
apply the closed-set inequality to each fixed closed neighborhood
of this line in the rectangle. The limit also dominates
\[
  d_i\,\delta_0\otimes\bigl(\alpha_i\vert_{[-R,R]}\bigr),
\]
as is seen by giving each retained point of $A_i$ weight $1/n$
before normalizing the island. If this restriction of $\alpha_i$
had a nonatomic part, Lemma~\ref{lem:mass-on-line} would put the
entire limiting measure on $U=0$, a contradiction. Letting $R$
increase to infinity through continuity radii shows that $\alpha_i$
is purely atomic on $\R$. The remaining mass can lie only at the
two endpoints $\pm\infty$.

\proofpart{Weights on finite triples}
Since each $\alpha_i$ is purely atomic,
\eqref{eq:marginal-domination} implies that $\eta$ is carried by
the product of three countable sets. Let $S$ be the set of its
atoms in $\R^3$. For $z\in S$ put
\[
  u(z)=\sigma\eta\bigl(\{z\}\bigr),
  \qquad \pi_{ij}(z)=\rho_{ij}\Bigl(\bigl\{(z_i,z_j)\bigr\}\Bigr).
\]
We claim that
\begin{equation}
  \label{eq:atom-weight}
  u(z)^3\le\pi_{12}(z)\pi_{13}(z)\pi_{23}(z).
\end{equation}
Indeed, take open intervals $B_i$ about $z_i$ with $\alpha_i$-null
boundaries. The subsets with $Y_i\in B_i$ have limiting relative
sizes $\alpha_i(B_i)>0$ by convergence and
\eqref{eq:marginal-domination}. The open box has $\eta$-mass at
most $\liminf_n(e'/e)$ for these subsets. Apply \eqref{eq:subclasses},
then shrink the intervals to their centers. This gives
$u(z)\le\prod_i\alpha_i\bigl(\{z_i\}\bigr)^{2/3}$, as claimed.

Write $m=\sum_{z\in S}u(z)$ and
$g=\max_i\alpha_i\bigl(\{-\infty,+\infty\}\bigr)$. Each $\alpha_i$ gives
the closed interval $[-1,1]$ mass at least $1-\delta$, so
$g\le\delta$. A triple in the support of $\eta$ outside $\R^3$
has at least two infinite entries. Summing
\eqref{eq:marginal-domination} over the three pairs gives
$m\ge\sigma(1-3Cg^2)$.

On the other hand, any two coordinates determine the third on $S$.
Thus $\sum_{z\in S}\pi_{ij}(z)\le1$, with bound $1-g$ for both
pairs involving an index attaining the maximum in $g$. By the
arithmetic--geometric mean inequality in \eqref{eq:atom-weight},
\[
  \sigma(1-3Cg^2)\le m
    \le \frac{1}{3}\sum_{z\in S}
      \bigl(\pi_{12}(z)+\pi_{13}(z)+\pi_{23}(z)\bigr)
    \le1-\frac{2}{3}\,g.
\]
Since $3Cg^2\le g/3$, we obtain $g\le3(1-\sigma)$. In particular
$m$ can be made arbitrarily close to $1$, independently of the $d_i$.

\proofpart{Comparing two triples}
Extend the measure $\sigma\eta\vert_{\R^3}$ by $0$ to $\clR^3$ and
let $\nu_{ij}$ be its marginal on coordinates $i,j$. Its total
mass is $m$, whereas $\rho_{ij}$ has mass $1$. We first show that
$\nu_{ij}$ is close to $\rho_{ij}$ when $m$ is close to $1$. For
fixed $z\in S$ suppress the argument $z$ in $u$ and $\pi_{ij}$.
For distinct $i,j,h$, the arithmetic--geometric mean inequality
for four terms gives
\[
  4u\le \pi_{ih}+\pi_{jh}+2\sqrt{\pi_{ij}u},
\]
since the four terms on the right, counting the square root twice,
have product $\pi_{ih}\pi_{jh}\pi_{ij}u\ge u^4$.

Write $\nu_{ij}(a,b)$ and $\rho_{ij}(a,b)$ for the masses at
$(a,b)$. Since any two entries determine the third on $S$, we have
$\nu_{ij}(z_i,z_j)=u(z)$ and $\rho_{ij}(z_i,z_j)=\pi_{ij}(z)$.
Sum the preceding inequality over $z\in S$, using
$\sum_S\pi_{ih},\sum_S\pi_{jh}\le1$. In the square root term we
can include all pairs of atoms of $\alpha_i,\alpha_j$ since the
additional pairs have $\nu_{ij}$-mass $0$. Thus
\[
  4m\le2+2\sum_{a,b}\sqrt{\nu_{ij}(a,b)\rho_{ij}(a,b)}.
\]
Consequently, suppressing the arguments,
\[
  \sum_{a,b}\Bigl(\sqrt{\nu_{ij}}-\sqrt{\rho_{ij}}\Bigr)^2
    \le 1+m-(4m-2)=3(1-m),
  \qquad
  \lVert\nu_{ij}-\rho_{ij}\rVert_1\le2\sqrt{3(1-m)},
\]
where $\lVert\,\cdot\,\rVert_1$ sums absolute masses. The last inequality
follows by factoring the difference and using Cauchy--Schwarz,
since $\sum_{a,b}\bigl(\sqrt{\nu_{ij}}+\sqrt{\rho_{ij}}\bigr)^2
\le2(m+1)\le4$.

For $z,z'\in S$, let $s_i$ be $1$, $0$, or $-1$ according as $z_i$
is greater than, equal to, or less than $z'_i$. Two distinct
triples with sum $0$ must differ in both directions. Whether the
third comparison is strict or a tie, we have
\begin{equation}
  \label{eq:signs}
  \sum_{i<j}s_i s_j=-\mathbf{1}_{\{z\ne z'\}}.
\end{equation}
Under $\rho_{ij}\otimes\rho_{ij}$ the two signs are independent
and each has mean $0$ by symmetry, with the same comparison
convention at infinity. Replacing $\rho_{ij}\otimes\rho_{ij}$ by
$\nu_{ij}\otimes\nu_{ij}$ changes the integral of $s_i s_j$ by at
most $(1+m)\lVert\nu_{ij}-\rho_{ij}\rVert_1$, by replacing one factor at
a time. Summing \eqref{eq:signs} with weights $u(z)u(z')$
therefore gives
\[
  m^2-\sum_{z\in S}u(z)^2
    =-\sum_{i<j}\int s_i s_j\,d(\nu_{ij}\otimes\nu_{ij})
    \le12\sqrt{3(1-m)}.
\]
Since $\sum_S u^2\le m\sup_S u$, for $m>0$ it follows that
\[
  \sup_{z\in S}u(z)\ge m-\frac{12\sqrt{3(1-m)}}{m}.
\]

\proofpart{A narrower strip}
Choose $m_0\in(0,1)$ so close to $1$ that
\[
  m_0-\frac{12\sqrt{3(1-m_0)}}{m_0}>(1-\delta)^{2/3}.
\]
The bounds $g\le3(1-\sigma)$ and $m\ge\sigma(1-3Cg^2)$ show that
we may choose the original $\sigma_0$ sufficiently close to $1$
that every sequence with $\sigma>\sigma_0$ has $m>m_0$. This
choice depends only on $C$ and $\delta$, not on the densities
$d_i$ or on any weak limit. On such a sequence there is a triple
$c=(c_1,c_2,c_3)\in S$ with $u(c)>(1-\delta)^{2/3}$. By
\eqref{eq:atom-weight}, $\alpha_i\bigl(\{c_i\}\bigr)>1-\delta$ for each $i$.

In each finite configuration choose an affine function $F$ with
$w_iF(X_i)=c_i$ for every $i$. The first two equations determine
$F$. They imply the third because $\sum_i w_iF(X_i)=0$ for every
affine $F$ and $\sum_i c_i=0$. Uniformly on $A_i$,
$w_iF(x)=c_i+o(1)$. Indeed, using the other two centers to
compute the slope gives
\[
  \lvert w_i\rvert\,r_i\,\lvert F'\rvert
    \le r_i\biggl(\frac{\lvert c_j\rvert}{\lvert w_j\rvert}
                 +\frac{\lvert c_h\rvert}{\lvert w_h\rvert}\biggr)
    =o(1)
\]
by \eqref{eq:separation}. By the open-set inequality for the
intervals $(c_i-1/4,c_i+1/4)$, for all large $n$ more than a
$1-\delta$ fraction of each $A_i$ has $\lvert Y_i-c_i\rvert<1/4$. On these
points
\[
  \Bigl\lvert w_i\bigl(y-L(x)-HF(x)\bigr)\Bigr\rvert
    =H\bigl\lvert Y_i-w_iF(x)\bigr\rvert<H/2.
\]
Thus the line $y=L(x)+HF(x)$ satisfies the required bounds with
$H/2$ in place of $H$, a contradiction.
\end{proof}

\begin{example}
The conclusion of Proposition~\ref{prop:three-strips} can fail
without the assumption on the ambient set, even when no four
points are collinear. For an integer $m\ge4$, take the points
of $y=x^3$ with
\[
  x=j+\frac{u}{m^2},
  \qquad j\in\{-1,0,1\},\quad u\in\mathbb{Z},\quad \lvert u\rvert\le m.
\]
For each $j$ the corresponding set lies in the strip $\lvert x-j\rvert\le1/m$,
so \eqref{eq:separation} holds as $m\to\infty$. No line contains
four points, and three distinct points are collinear exactly when
their abscissae sum to $0$, by the equation $x^3-ax-b=0$ for
intersections with $y=ax+b$; compare \cite[Example~1.6]{ES}.
For each offset $u$ in one strip there are $2m+1-\lvert u\rvert$ ways to
choose the other two offsets with sum $-u$. Thus every point lies
in at least $m+1$ triples meeting all three strips, and there are
$3m^2+3m+1$ such triples. With no four points collinear, these
give as many distinct lines.

Yet any two points of the rightmost strip determine an ordinary
line. The third root is at most $-2+2/m<-1-1/m$. Thus the set
also determines quadratically many ordinary lines. The points in
this strip form both an island and a clique. The rightmost point
sees the other $2m$ points in the strip, which themselves form an
island. This violates the island bound for every fixed $M$ once
$m$ is large.

The example also illustrates the role of
Lemma~\ref{lem:mass-on-line}. In the common affine coordinates
$\bigl(x,m(y-x)\bigr)$ we have
\[
  m(y-x)=(3j^2-1)\,\frac{u}{m}+O(1/m)
\]
uniformly in $u$. Since $u/m$ becomes uniformly distributed on
$[-1,1]$, the empirical measure of each set converges to the
uniform measure on a nondegenerate vertical segment at $x=j$.
By Lemma~\ref{lem:mass-on-line}, the limiting measure for the
union cannot arise from sets in $\cF$, since it gives positive
nonatomic mass to three different lines.
\end{example}

\section{Rescaling consecutive blocks of points}
\label{sec:blocks}

We use Proposition~\ref{prop:three-strips} to find a large block of
consecutive points with an atomless limit after rescaling.
We then use that block to exclude two atoms in the original
coordinate distribution.

\subsection{A block with an atomless limit}

\begin{lemma}
\label{lem:atomless-block}
Let $P_n\in\cF$ and let $x$ be an affine coordinate taking distinct
values on $P_n$, possibly depending on $n$. Along a subsequence
there are consecutive blocks $B_n$ of size $\Omega(n)$ in the
order by $x$ such that the empirical distributions on $B_n$ of
\[
  \frac{x-\min_{B_n}x}{\max_{B_n}x-\min_{B_n}x}
\]
converge weakly to an atomless probability measure.
\end{lemma}

\begin{proof}
Each block is an island, and the rescaled coordinate is affine.
Thus if the conclusion fails, Lemma~\ref{lem:marginal-dichotomy}
implies that every such limit is purely atomic. We use normalized
ranks in $(0,1)$ to specify blocks as $n$ varies.
Write $x_1<\cdots<x_n$ for the ordered values, and let
$Q_n(t)=x_{\lceil nt\rceil}$ for $0<t<1$. For rational
$0<u<v<1$ consider the block with indices $\lceil nu\rceil$
through $\lceil nv\rceil$. In that block the rescaled coordinate
is $\bigl(x-Q_n(u)\bigr)/\bigl(Q_n(v)-Q_n(u)\bigr)$. For any fixed $u<v$ its
denominator is positive for all sufficiently large $n$.
Pass to a diagonal subsequence on which the empirical distributions
of these rescaled coordinates converge for all such blocks, say
to $\nu_{u,v}$. At the same time, require all ratios of two
differences of the form $Q_n(v)-Q_n(u)$ with rational $u<v$ to
converge in $[0,\infty]$. There are only countably many choices.

For almost every pair of ranks $p<q$ we will find a block $[u,v]$
on which their rescaled coordinates stay a positive distance apart.
Pure atomicity will then give neighborhoods of $p,q$ concentrating
at two distinct coordinate values.

\proofpart{Distances from a fixed rank}
Fix a rational $t\in(0,1)$. Consider any closed interval
$I\subset(t,1)$ of positive length with rational endpoints.
The corresponding block is an island. For large $n$ it lies
strictly to the right of the line $x=Q_n(t)$. Apply
Lemma~\ref{lem:dyadic-distances} to that block and this line.
The distances are a common multiple of $x-Q_n(t)$, so at least
a fraction $c$ of the points in the block have
$x-Q_n(t)\in[d,2d]$ for some $d>0$. They occupy consecutive ranks.

Along a further subsequence their extreme normalized ranks converge
to limits at least $c\lvert I\rvert$ apart. Choose a closed interval
$[u,v]\subset I$ of length at least $c\lvert I\rvert/2$ with rational endpoints
strictly between these limits. Then
\[
  \frac{Q_n(v)-Q_n(t)}{Q_n(u)-Q_n(t)}\le2
\]
along that further subsequence. Since this ratio converges along
the original diagonal subsequence, its limit there is at most $2$.
In particular, it is eventually at most $3$ on the original
diagonal subsequence.

Let $G_t^+$ be the union of the open intervals $(u,v)$ with
rational endpoints $t<u<v<1$ for which this limiting ratio is
at most $2$. Every rational-endpoint interval $I\subset(t,1)$
of positive length thus contains an interval in $G_t^+$ of
length at least $c\lvert I\rvert/2$. Approximating arbitrary intervals from
within by rational-endpoint intervals gives
$\lvert I\cap G_t^+\rvert\ge c\lvert I\rvert/2$ for every interval
$I\subset(t,1)$, where $\lvert\,\cdot\,\rvert$ here denotes Lebesgue
measure. By the Lebesgue density theorem the complement of $G_t^+$ in
$(t,1)$ has
measure $0$. The same argument on $(0,t)$ gives a full-measure union
$G_t^-$ of rational-endpoint intervals $(u,v)$ for which
\[
  \lim_{n\to\infty}
    \frac{Q_n(t)-Q_n(u)}{Q_n(t)-Q_n(v)}\le2.
\]

\proofpart{Intervals of constancy}
Fix rational $0<u<v<1$. To each atom $z$ of $\nu_{u,v}$ assign
the open interval of ranks
\[
  \Bigl(
    u+(v-u)\nu_{u,v}\bigl((-\infty,z)\bigr),\;
    u+(v-u)\nu_{u,v}\bigl((-\infty,z]\bigr)
  \Bigr).
\]
On this interval the quantile function of $\nu_{u,v}$, evaluated
at the relative rank $(t-u)/(v-u)$, is constant with value $z$.
The length of the interval is $(v-u)\nu_{u,v}\bigl(\{z\}\bigr)$. These
intervals are disjoint and have total length $v-u$ by pure
atomicity. For each $t$ in the interval corresponding to $z$,
\[
  \frac{Q_n(t)-Q_n(u)}{Q_n(v)-Q_n(u)}\longrightarrow z.
\]
Indeed, the distribution functions of the normalized blocks
converge at continuity points arbitrarily close to $z$ on either
side, and their values there eventually bracket the relative rank
of point $\lceil nt\rceil$ in the block, which tends to
$(t-u)/(v-u)$. By monotonicity, for any closed subinterval
$[s_1,s_2]$ of this open interval,
$Q_n(s_2)-Q_n(s_1)=o\bigl(Q_n(v)-Q_n(u)\bigr)$.

\begin{figure}[tbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
    \fill[deepblue!8] (2.04,0) rectangle (3.9,1.18);
    \fill[deepteal!11] (6.64,0) rectangle (8.49,2.36);
    \draw[->] (0,0)--(10.65,0) node[right] {rank};
    \draw[->] (0,0)--(0,3.18);
    \node[anchor=west] at (.11,3.03) {normalized $x$};
    \draw[black!55,densely dashed]
      (0,1.18)--(1.39,1.18) (0,2.36)--(5.99,2.36);
    \node[left] at (0,1.18) {$z$};
    \node[left] at (0,2.36) {$z'$};
    \draw[thick,black!75]
      (0,.36)--(1.39,.36) (4.72,1.72)--(5.99,1.72)
      (9.12,2.83)--(10.17,2.83);
    \draw[very thick,deepblue] (1.39,1.18)--(4.72,1.18);
    \draw[very thick,deepteal] (5.99,2.36)--(9.12,2.36);
    \foreach \x/\y in {
      0/.36,1.39/.36,1.39/1.18,4.72/1.18,4.72/1.72,
      5.99/1.72,5.99/2.36,9.12/2.36,9.12/2.83,10.17/2.83}
      \draw[fill=white] (\x,\y) circle (1.25pt);
    \draw[deepblue,very thick] (2.04,.10)--(2.04,0)--(3.9,0)--(3.9,.10);
    \draw[deepteal,very thick] (6.64,.10)--(6.64,0)--(8.49,0)--(8.49,.10);
    \draw[deepblue,dashed] (3,0)--(3,1.18);
    \draw[deepteal,dashed] (7.43,0)--(7.43,2.36);
    \fill[deepblue] (3,1.18) circle (1.7pt);
    \fill[deepteal] (7.43,2.36) circle (1.7pt);
    \foreach \x/\lab in {0/u,3/p,7.43/q,10.17/v}
      \draw (\x,0)--++(0,-.08) node[below] {$\lab$};
  \end{tikzpicture}
  \caption{An example with five atoms. The horizontal axis gives
    normalized rank in the full set. The vertical axis gives the
    coordinate after rescaling the block $[u,v]$. The shaded rank
    intervals lie strictly inside two different intervals of constancy.
    Their widths in the rescaled coordinate tend to $0$, while the
    distance between them tends to $z'-z>0$.}
  \label{fig:ranks}
\end{figure}

\proofpart{Separating two ranks}
Remove the rational ranks from $(0,1)$. For each such rank $t$,
also remove $(0,t)\setminus G_t^-$ and $(t,1)\setminus G_t^+$.
Finally, for every rational $0<u<v<1$, remove from $(u,v)$ the
complement of the open intervals of constancy just constructed
for $\nu_{u,v}$. These are countably many null sets. Denote the
remaining full-measure set by $G$.

For any $p,q\in G$ with $p<q$, choose a rational $t$ between
them. The distance argument gives an interval about $p$ to the
left of $t$ and an interval about $q$ to its right. Let $u$ be
the left endpoint of the first and $v$ the right endpoint of the
second. For all large $n$,
\begin{align*}
  Q_n(t)-Q_n(u)&\le3\bigl(Q_n(t)-Q_n(p)\bigr),\\
  Q_n(v)-Q_n(t)&\le3\bigl(Q_n(q)-Q_n(t)\bigr).
\end{align*}
Adding, we see that the rescaled distance between the two
coordinates in the block $[u,v]$ is at least $1/3$. Since $u,v$
are rational and $p,q\in G$, both ranks lie in open intervals of
constancy for this particular block. Their limiting coordinates
differ by at least $1/3$, so the two intervals of constancy are
different, as in Figure~\ref{fig:ranks}. Choose open intervals
about $p$ and $q$ with rational endpoints and closures inside
their respective intervals of constancy. The corresponding two
blocks lie in parallel strips whose widths are $o(1)$ times the
distance between them.

\proofpart{Choosing three intervals}
For each collinear triple of indices $i<j<h$ put mass $1/n^2$
at $(i/n,j/n,h/n)$. By Section~\ref{subsec:counting} the resulting
measures on $[0,1]^3$ have total mass bounded below by a positive
constant and above by $K$. Pass to a nonzero weak limit $\tau$.
Each two-coordinate marginal of $\tau$ is at most $K$ times
planar Lebesgue measure, since before passage to the limit the
marginal is dominated by $K$ times the product of the uniform
distributions on the grid $\{1/n,2/n,\ldots,1\}$. Thus $\tau$
gives mass $0$ to ties, boundary ranks, and triples with any
coordinate outside $G$.

For $\tau$-almost every $(p,q,r)$ we therefore have $0<p<q<r<1$
and the preceding construction applies to all three pairs.
Intersect the two neighborhoods at each rank, obtaining an open
box $J_1\times J_2\times J_3$ with rational endpoints.
Take the three blocks to consist of the indices $i$ with $i/n\in J_h$,
for $h=1,2,3$, respectively. Each has size $n\lvert J_h\rvert+O(1)$. If
$J_h=(s_1,s_2)$, its coordinates lie between $Q_n(s_1)$ and
$Q_n(s_2)$, so the width bounds for the closed rank intervals
apply. For each pair, restriction to the smaller neighborhoods
can only decrease the widths and increase the separation. Thus
the smallest closed coordinate intervals containing the three
blocks, with midpoints as centers and half-widths as radii,
satisfy \eqref{eq:separation}.

There are only countably many such boxes, and their union has full
$\tau$-mass. Fix one with mass $b>0$. Its mass in the finite
measure is exactly $1/n^2$ times the number of counted triples
meeting the three blocks in order. By the open-set inequality,
the lower limit of these masses is at least $b$. Thus at least
$bn^2/2$ triples meet the three blocks for all sufficiently large
$n$ along the subsequence, contrary to
Proposition~\ref{prop:three-strips}.
\end{proof}

\subsection{Ruling out two atoms}

An affine map taking a shrinking interval about one atom onto
$[0,1]$ would make the coordinates near a second atom unbounded.
The projective maps $\Psi_d$ of Section~\ref{subsec:projective}
allow us to expand the interval while keeping both groups of
coordinates bounded.

\begin{corollary}
\label{cor:at-most-one-atom}
If $P_n\in\cF$ and all $x$-coordinates lie in a fixed bounded
interval, every weak limit of $x_\#\mu_{P_n}$ has at most one atom.
\end{corollary}

\begin{proof}
Suppose $x_\#\mu_{P_n}\to\nu$ with atoms at $a<b$. We may assume
$x$ takes distinct values. Complete $x$ to affine coordinates
$(x,y)$ and replace $x$ by $x+\varepsilon_n y$, choosing
$\lvert\varepsilon_n\rvert\max_{p\in P_n}\bigl\lvert y(p)\bigr\rvert\le1/n$
and avoiding the finitely many coefficients giving ties. The limit is
unchanged.

Cut out islands $W_n$ by intervals about $a$ shrinking so slowly
that $\lvert W_n\rvert/n\to\nu\bigl(\{a\}\bigr)$. Apply
Lemma~\ref{lem:atomless-block} to these islands. Along a subsequence
there are blocks $B_n\subseteq W_n$ of size $\Omega(n)$ on which
$z=(x-a_n)/d_n$ has an atomless limiting distribution, where
$a_n=\min_{B_n}x\to a$ and $d_n=\max_{B_n}x-a_n\to0$.

Return to $P_n$ so as to retain points near $b$. On the island
$V_n=\bigl\{p\in P_n:x(p)\ge a_n\bigr\}$ translate the first coordinate by
$-a_n$ and apply $\Psi_{d_n}$, obtaining
\[
  (X,Y)=\Psi_{d_n}(x-a_n,y)
    =\left(\frac{x-a_n}{x-a_n+d_n},
            \frac{y}{x-a_n+d_n}\right).
\]
Here the denominator is at least $d_n>0$ and $0\le X<1$.
On $B_n$ the formula is $X=z/(1+z)$, a fixed continuous injection
of $[0,1]$ into $[0,1/2]$. On a fixed sufficiently small
neighborhood of $b$, we have $1-X=d_n/(x-a_n+d_n)\to0$
uniformly (Figure~\ref{fig:rescale}).

\begin{figure}[tbp]
  \centering
  \begin{tikzpicture}[x=11.4cm,y=1cm,>=Stealth,font=\small]
    \draw[->,black!70] (-.045,2.05)--(1.048,2.05) node[right] {$t$};
    \draw[->,black!70] (-.045,0)--(1.048,0) node[right] {$X$};
    \fill[deepblue!6] (0,2.05)--(.1,2.05)--(.5,0)--(0,0)--cycle;
    \fill[deepteal!7]
      (.6,2.05)--(.9,2.05)--(.9,0)--({.6/.7},0)--cycle;
    \foreach \u in {0,.025,.05,.075,.1}{
      \draw[deepblue!70,densely dashed] (\u,2.05)--({\u/(\u+.1)},0);
      \fill[deepblue] (\u,2.05) circle (1.55pt)
        ({\u/(\u+.1)},0) circle (1.55pt);
    }
    \foreach \u in {.6,.7,.8,.9}{
      \draw[deepteal!80,densely dashed] (\u,2.05)--({\u/(\u+.1)},0);
      \fill[deepteal] (\u,2.05) circle (1.6pt)
        ({\u/(\u+.1)},0) circle (1.45pt);
    }
    \draw[very thick,deepblue] (0,2.05)--(.1,2.05) (0,0)--(.5,0);
    \draw[very thick,deepteal]
      (.6,2.05)--(.9,2.05) ({.6/.7},0)--(.9,0);
    \node[above] at (0,2.05) {$0$};
    \node[above] at (.1,2.05) {$d_n$};
    \node[above,deepteal!85!black] at (.75,2.05) {near $b-a_n$};
    \node[below] at (0,0) {$0$};
    \node[below] at (.5,0) {$1/2$};
    \draw (1,.07)--(1,-.07) node[below] {$1$};
    \node at (.495,1.06) {$\displaystyle X=\frac{t}{t+d_n}$};
  \end{tikzpicture}
  \caption{First coordinates before and after $\Psi_{d_n}$, with
    $t=x-a_n$ and $d_n=1/10$ in the drawing. The map takes $[0,d_n]$
    onto $[0,1/2]$. For $t$ in any fixed interval $[\alpha,\beta]$
    with $\alpha>0$, the image tends uniformly to $1$ as $d_n\to0$.}
  \label{fig:rescale}
\end{figure}

Both groups contain a positive fraction of $V_n$. Thus any weak
limit of the $X$-coordinate distributions has an atom at $1$
and dominates a positive multiple of the atomless distribution
from the block, contrary to Lemma~\ref{lem:marginal-dichotomy}.
\end{proof}

\section{From strips to ellipses}
\label{sec:ellipses}

\subsection{Gaps and separating strips}

A segment joining points on opposite sides of an empty strip can
be blocked on either side. Nevertheless, if all the points on the
less populated side lie sufficiently close to the strip, their
number is bounded in terms of $k$ and $M$. We shall need the more
general estimate in which the strip itself may contain points.

The key is that Corollary~\ref{cor:at-most-one-atom} applies to
any sequence of islands whose sizes tend to infinity. We first
show that a gap in the support would allow us to select islands
with half their mass accumulating at each end of the gap. We
then cut off points on the more populated side of the strip to
make the two sides nearly equal in size. A strip containing too
few points would now produce just such a gap, after a projective
transformation to keep the coordinates bounded.

For an affine coordinate $s$, let $N_-,N_0,N_+$ count the points
of $P$ in $s<-1/2$, $\lvert s\rvert\le1/2$, and $s>1/2$, respectively
(Figure~\ref{fig:strip}). The condition $s\ge-3$ puts the points
on the left within a distance of $5/2$ times the width of the strip.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1.56cm,y=1cm,>=Stealth,font=\small]
    \fill[deepteal!11] (-.5,-.22) rectangle (.5,1.3);
    \draw[black!45,dashed] (-3,-.22)--(-3,1.32);
    \draw[deepteal,semithick]
      (-.5,-.22)--(-.5,1.32) (.5,-.22)--(.5,1.32);
    \draw[<->,thin] (-3,1.25)--(-.5,1.25)
      node[above,midway] {$5w/2$};
    \draw[<->,thin] (-.5,1.25)--(.5,1.25)
      node[above,midway] {$w$};
    \foreach \x/\y in {-2.8/.24,-2.4/.9,-1.85/.52,-1.49/.09,-.86/.81}
      \fill[deepblue] (\x,\y) circle (1.7pt);
    \foreach \x/\y in {-.26/.7,.19/.28}
      \fill[deepteal] (\x,\y) circle (1.7pt);
    \foreach \x/\y in {
      .78/.51,1.32/.89,1.64/.09,2.15/.68,
      2.48/.29,3.04/.97,3.58/.19,4.5/.67}
      \fill[black!82] (\x,\y) circle (1.7pt);
    \node[below,deepblue] at (-1.75,-.16) {$N_-$};
    \node[below,deepteal!80!black] at (0,-.16) {$N_0$};
    \node[below] at (2.53,-.16) {$N_+$};
  \end{tikzpicture}
  \caption{The three counts in Lemma~\ref{lem:strip-gap}. The strip
    has width $w$. All $N_-$ points on the left lie within $5w/2$
    of the strip. There is no restriction on the distances of the
    $N_+$ points on the right.}
  \label{fig:strip}
\end{figure}

\begin{lemma}
\label{lem:strip-gap}
Let $P_n\in\cF$ and suppose all $x$-coordinates lie in a fixed
bounded interval. The support of every weak limit of
$x_\#\mu_{P_n}$ is an interval, possibly a single point.

Moreover, there is a constant $A=A(k,M)\ge1$ such that for every
$P\in\cF$ and every affine coordinate $s$ with $s(p)\ge-3$ for
$p\in P$,
\[
  N_-\le N_+\qquad\Longrightarrow\qquad N_-\le A(1+N_0).
\]
\end{lemma}

\begin{proof}
Suppose $(a,b)$ is a gap with both endpoints in the support of the
limiting distribution. Make the $x$-values distinct as in
Corollary~\ref{cor:at-most-one-atom}. For fixed
$0<\varepsilon<(b-a)/2$, the middle interval
$[a+\varepsilon,b-\varepsilon]$ contains $o(n)$ values. The open
$\varepsilon$-neighborhoods of $a$ and $b$ each contain
$\Omega_\varepsilon(n)$ values. Let $m$ be the smaller of these
two counts. Retain the middle interval, the last $m$ points before
it, and the first $m$ after it. This consecutive block is an island.
The two groups of $m$ points lie in the respective
$\varepsilon$-neighborhoods of $a$ and $b$. For fixed $\varepsilon$
we have $m\to\infty$ and the middle count is $o(m)$. Let
$\varepsilon\downarrow0$ sufficiently slowly to preserve both
properties. The empirical distributions of the $x$-coordinates
on these islands converge to $(\delta_a+\delta_b)/2$, contrary to
Corollary~\ref{cor:at-most-one-atom}.

If the second assertion failed, we could have $N_-\le N_+$,
$N_-\to\infty$, and $N_0=o(N_-)$ with $s\ge-3$. Keep all points
with $s\le1/2$ and the first $N_-$ to their right, including ties
at the last value. This gives an island with at most $k-2$ extra
points. We still need to bound the coordinates on the right.

Complete $s$ to affine coordinates $(s,t)$ and apply
\[
  (X,Y)=\Psi_1(s+3,t)
    =\left(\frac{s+3}{s+4},\frac{t}{s+4}\right).
\]
The denominator is at least $1$. The two sides map into
$X\in[0,5/7]$ and $X\in[7/9,1]$, respectively. In any weak
limit of the $X$-coordinate distributions both closed intervals
have mass at least $1/2$, leaving a gap in the support.
This contradicts the first assertion.
\end{proof}

\begin{lemma}
\label{lem:interior-support}
If $\cF$ contains arbitrarily large sets, there are sets
$P_n\in\cF$ in a fixed compact rectangle such that $\mu_{P_n}$
converges weakly to a measure $\mu$ giving mass $0$ to every
line and having support with nonempty interior.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:atomless-block} to a sequence of sets in
$\cF$ of increasing size, using coordinates that take distinct
values. The resulting blocks are islands and their rescaled first
coordinates have an atomless limit. Lemma~\ref{lem:marginal-dichotomy}
therefore supplies a sequence in a fixed compact rectangle with
limiting measure $\mu$ giving mass $0$ to every line.

We claim $\supp\mu$ is convex. Otherwise, after rotation, some
horizontal segment has endpoints in the support and an interior
point in an open disk of mass $0$. Take a thin closed rectangle
with the two endpoints in its interior, and a vertical strip of
positive width separating them whose intersection with the rectangle
lies inside the disk. The rectangle has positive mass on each side
of this strip and its boundary has measure $0$. First restrict to
this rectangle, then record horizontal coordinates. Their limiting
distribution, the first marginal of the normalized restriction of
$\mu$, has a gap, contrary to Lemma~\ref{lem:strip-gap}. The
convex support lies in no line, so it contains a triangle of
positive area.
\end{proof}

\subsection{Counting points in ellipses}
\label{subsec:ellipse-counts}

In the strip estimate of Lemma~\ref{lem:strip-gap}, $N_0=0$
implies $N_-\le A$. The limit of $N_-/n$ alone cannot
distinguish $N_-=1$ from $N_-=\bigl\lfloor\sqrt{n}\bigr\rfloor$.

Fix $p$ in the interior of the support in
Lemma~\ref{lem:interior-support}. Every fixed open cone with
vertex $p$ contains a positive fraction of the points for all
large $n$, whereas any disk shrinking to $p$ contains only $o(n)$
points since $p$ is not an atom. This will give $N_-\le N_+$ in
Figure~\ref{fig:cone}. We rescale about $p$ to put the $T$-th
nearest point at distance $1$ for a fixed large integer $T$,
giving each point mass $1$ and retaining multiplicities in the
limit.

P\'or and Wood keep all their points in the initial triangle.
In fact, every nondegenerate triangle spanned by their set
contains infinitely many of its points
(Section~\ref{subsubsec:infinite-sets}). Our rescaling puts fewer
than $T$ points in the disk of radius $1/2$ about the origin.
We will use the strip bound in cones to control the count at
each doubling of the disk. Iteration gives local finiteness
in the limit.

Even with these bounds, a blocked pair can become visible in
the support of the limit. In $\{(0,0),(1/n,0),(1,0)\}$ with
$n\ge2$, the blocker merges with the origin, leaving mass $2$
there and none on the open segment. Section~\ref{sec:completion}
uses only the counting inequality for ellipses. We prove it for
each fixed ellipse in all sufficiently large rescaled sets.
Lemma~\ref{lem:counting-limit} passes it to the limit by slightly
enlarging the ellipse to account for mass on its boundary.

An ellipse is closed, filled, and nondegenerate. Write $cE$ for
the dilation of $E$ by $c>0$ about its center.

\begin{lemma}
\label{lem:counting-limit}
Let $\xi_n$ be locally finite counting measures on $\R^2$ with
uniformly bounded mass on each compact set. There is a subsequence
converging vaguely to a locally finite counting measure $\xi$.
Suppose also that for some fixed $D$ and each fixed ellipse $E$,
\[
  \xi_n(2E)\le D\bigl(1+\xi_n(E)\bigr)
\]
for all sufficiently large $n$, where the threshold may depend on
$E$. Then every vague subsequential limit satisfies the same
inequality for every ellipse.
\end{lemma}

\begin{proof}
On each closed disk $\overline{B}(0,j)$ of positive integer radius,
the lists of points, counted with multiplicity, have uniformly
bounded lengths. Take a diagonal subsequence on which each length
is eventually constant and, after enumeration, each list converges
in the corresponding finite Cartesian power of the disk. If a
continuous function has compact support in the open disk $B(0,j)$,
its integral is computed using the $j$-th list or any larger list.
Thus the limiting counting measures agree on the interiors of the
smaller disks. They define a locally finite counting measure $\xi$
on $\R^2$, counting coincident points with multiplicity. The
subsequence converges to $\xi$ against every continuous function
of compact support, that is, vaguely.

Now take any vaguely convergent subsequence, again denoted by
$\xi_n$, and write $\xi$ for its limit. Fix an ellipse $E$ and
$\varepsilon>0$, and put $E'=(1+\varepsilon)E$. Since $2E$ lies
in the interior of $2E'$ and $E'$ is compact, the open- and
compact-set bounds for vague convergence give
\[
  \xi(2E)
    \le\liminf_n\xi_n(2E')
    \le D\Bigl(1+\limsup_n\xi_n(E')\Bigr)
    \le D\bigl(1+\xi(E')\bigr).
\]
Letting $\varepsilon\downarrow0$ gives the assertion. The
subsequence was fixed before $E$ was chosen.
\end{proof}

\begin{proposition}
\label{prop:ellipse-measure}
If $\cF$ contains arbitrarily large sets, there exist a constant
$D$ and an infinite locally finite counting measure $\xi$ on
$\R^2$ such that every ellipse $E$ satisfies
\begin{equation}
  \label{eq:ellipse-doubling}
  \xi(2E)\le D\bigl(1+\xi(E)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Put $D=1+32A$ with $A$ as in Lemma~\ref{lem:strip-gap} and fix an
integer $T>D$. Take $P_n,\mu$ as in
Lemma~\ref{lem:interior-support} and $p$ in the interior of
$\supp\mu$. Write $r_n$ for the distance from $p$ to the $T$-th
nearest point of $P_n$, counting ties separately. Since $T\ge2$,
we have $r_n>0$ even if $p\in P_n$. Also $r_n\to0$ since every
neighborhood of $p$ has positive $\mu$-mass. In coordinates
$w=(z-p)/r_n$ put
\[
  \xi_n=\sum_{z\in P_n}\delta_{(z-p)/r_n}.
\]
We claim that for each fixed $E$, \eqref{eq:ellipse-doubling}
holds for $\xi_n$ once $n$ is sufficiently large, depending on
$E,T$.

\proofpart{Covering the annulus}
Send $E$ to the closed unit disk by an affine map
$(s,t)=\Phi w+b$ with invertible linear part $\Phi$. Consider
the cone
\[
  \mathcal{C}=\bigl\{(s,t):\lvert t\rvert\le(s+3)/5\bigr\}.
\]
On the cone $s\ge-3$, and $\lvert s\rvert\le1/2$ implies
$s^2+t^2\le1/4+(7/10)^2<1$. Thus the part of the cone in the
middle strip lies inside the unit disk (Figure~\ref{fig:cone}).
The annulus between radii $1$ and $2$ is covered by thirty-two
rotations of $\mathcal{C}\cap\{s<-1/2\}$. Indeed, choose equally
spaced directions. For each point of the annulus, take a negative
$s$-axis within $\pi/32$ of its direction. Then
$s\le-\cos(\pi/32)<-1/2$, $\lvert t\rvert\le2\sin(\pi/32)<1/5$, and $s+3\ge1$.

\begin{figure}[tbp]
  \centering
  \begin{tikzpicture}[x=1.43cm,y=1.43cm,>=Stealth,font=\small]
    \fill[deepblue!12] (-3,0)--(-.5,.5)--(-.5,-.5)--cycle;
    \fill[deepteal!22] (-.5,.5)--(.5,.7)--(.5,-.7)--(-.5,-.5)--cycle;
    \fill[black!4] (.5,.7)--(3.6,1.32)--(3.6,-1.32)--(.5,-.7)--cycle;
    \draw[black!55,thin,->] (-3.35,0)--(3.91,0) node[right] {$s$};
    \draw[black!55,thin,->] (0,-2.12)--(0,2.18) node[right] {$t$};
    \draw[thick,deepblue] (-3,0)--(3.6,1.32) (-3,0)--(3.6,-1.32);
    \draw[black!60,dashed] (-.5,-.5)--(-.5,.5) (.5,-.7)--(.5,.7);
    \draw[deepblue!85!black,semithick] (0,0) circle[radius=2];
    \draw[deepteal!85!black,thick] (0,0) circle[radius=1];
    \path[fill=deepblue!75,draw=deepblue]
      (174.375:1) arc (174.375:185.625:1)
      --(185.625:2) arc (185.625:174.375:2)--cycle;
    \fill (-3,0) circle (1.2pt);
    \node[below left=1pt] at (-3,0) {$-3$};
    \node[black!80,anchor=east] (sector) at (-2.10,1.30) {sector};
    \draw[thin,->] (sector.south east)--(-1.53,.055);
    \node[deepteal,above left=0pt] at (129:1) {$E$};
    \node[deepblue,above right=0pt] at (47:2) {$2E$};
    \draw[black!55,dashed]
      (-.5,-.5)--(-.5,-1.13) (.5,-.7)--(.5,-1.13);
    \node[font=\footnotesize] at (-.5,-1.34) {$-\tfrac{1}{2}$};
    \node[font=\footnotesize] at (.5,-1.34) {$\tfrac{1}{2}$};
    \node at (2.83,.47) {$s>\tfrac{1}{2}$};
    \draw[->,thin] (2.41,-.42)--(3.33,-.42);
    \node[deepteal] (middle) at (2.74,-1.58) {middle strip};
    \draw[thin,->,deepteal] (middle.west)--(.27,-.36);
  \end{tikzpicture}
  \caption{After sending $E$ to the unit disk, one cone covers the
    dark sector of angle $\pi/16$. The vertex of the cone lies $5/2$ strip
    widths to the left of the middle strip, as in Figure~\ref{fig:strip}.
    Inside the cone, the middle strip lies in $E$, and the unbounded
    region on the right supplies the points needed for the inequality
    $N_-\le N_+$ in Lemma~\ref{lem:strip-gap}.}
  \label{fig:cone}
\end{figure}

Absorb each rotation into $\Phi,b$ in turn. The part of the cone
with $s\le1/2$ contains $o(n)$ points. It is bounded in $w$, so
in the original coordinates it shrinks to $p$, where $\mu$ has no
atom. More explicitly, it is eventually contained in every fixed
closed disk about $p$; apply the closed-set inequality and then
shrink the disk. The part with $s>1/2$ contains $\Omega_E(n)$
points. In fact take a small fixed $d>0$ such that
$p+d\Phi^{-1}(1,0)$ is in the interior of the support. A
sufficiently small fixed open disk about this point maps into
$s>1/2$ inside the cone for all large $n$, since the vectors
$\Phi(z-p)$ there stay in a compact subset of
$\bigl\{(s,t):s>5\lvert t\rvert\bigr\}$. This disk has positive $\mu$-mass.

Thus $N_-=o(n)$, $N_+=\Omega_E(n)$, and $N_0\le\xi_n(E)$ in
each cone. Apply Lemma~\ref{lem:strip-gap} to these islands.
Adding the thirty-two bounds and the points in $E$ gives
\[
  \xi_n(2E)\le32A\bigl(1+\xi_n(E)\bigr)+\xi_n(E)
    \le D\bigl(1+\xi_n(E)\bigr),
\]
as claimed.

\proofpart{Passing to a counting measure}
By construction $\xi_n\bigl(\overline{B}(0,1/2)\bigr)<T$ and
$\xi_n\bigl(\overline{B}(0,1)\bigr)\ge T$. Iterating the claim on successive
doubles of the smaller disk bounds the counts on each compact set
uniformly in $n$: only finitely many fixed disks are needed for
any one compact set, and the finitely many initial indices do not
affect uniform boundedness. Lemma~\ref{lem:counting-limit} gives
a vague subsequential limit $\xi$ satisfying~\eqref{eq:ellipse-doubling}
for every ellipse. On the closed unit disk we have
\[
  \xi\bigl(\overline{B}(0,1)\bigr)
    \ge\limsup_n\xi_n\bigl(\overline{B}(0,1)\bigr)\ge T.
\]

Any finite counting measure satisfying~\eqref{eq:ellipse-doubling}
has mass at most $D$. For if its support lies in $\overline{B}(0,R)$,
$R>0$, the disk $E=\overline{B}\bigl((4R,0),5R/2\bigr)$ misses the support
and $2E$ covers it. Thus $T>D$ forces $\xi$ to be infinite.
\end{proof}

\section{Completion of the proof}
\label{sec:completion}

To see why eccentricity matters in \eqref{eq:ellipse-doubling},
consider the square lattice $\mathbb{Z}^2$. An axis-parallel
ellipse centered at $(0,1/2)$ with vertical semiaxis $1/3$
contains no lattice points. As its horizontal semiaxis grows,
its double contains arbitrarily many points on each of the
lines $y=0$ and $y=1$.

In answering a question of Gowers on Danzer sets, Solan, Solomon,
and Weiss \cite{SSW} used affine transformations to rule out
uniform positive lower and finite upper bounds on point counts
in convex sets of volume $1$. We use the affine invariance of
\eqref{eq:ellipse-doubling} to increase the mass of a line.

In Section~\ref{sec:blocks} we expanded a small interval about
one atom while keeping the other at finite distance. Here we
contract the points of a line to a single point while retaining a
second, distinct point in the limit. Since we count with multiplicity,
the line through the two points has more mass than the original line.

\begin{lemma}
\label{lem:no-ellipse-measure}
For any fixed $D<\infty$ there is no infinite locally finite counting
measure on $\R^2$ satisfying~\eqref{eq:ellipse-doubling} for all
ellipses.
\end{lemma}

\begin{proof}
The estimate is invariant under invertible affine maps, since such
a map sends $E$ and $2E$ to an ellipse and its double.
Lemma~\ref{lem:counting-limit} shows that the estimate also passes
to vague limits.

Every line has mass at most $D$. To see this for the $x$-axis,
fix $R>0$ and take the axis-parallel ellipse $E$ centered at
$(0,3\varepsilon/2)$ with semiaxes $2R,\varepsilon$. Its double
meets the axis in $\lvert x\rvert\le\sqrt{7}R$. The ellipse itself misses
the axis and is contained in
$[-2R,2R]\times[\varepsilon/2,5\varepsilon/2]$.
By local finiteness it is empty for all sufficiently small
$\varepsilon>0$. Apply \eqref{eq:ellipse-doubling} and let
$R\to\infty$.

Suppose such measures exist. Among all infinite locally finite
counting measures satisfying~\eqref{eq:ellipse-doubling} for the
given $D$, choose a measure $\xi$ and a line of largest possible
mass $m$. This is possible since positive line masses are integers
at most $D$. Put this line on the $x$-axis with one of its support
points at the origin.

Fix an integer $T>D$. For $t\downarrow0$ apply $(x,y)\mapsto(tx,y)$
and let $a_t$ be the distance from the origin to the $T$-th nearest
point in these coordinates, counting multiplicities. Since $\xi$
is infinite, $a_t$ is finite. Since $\xi\bigl(\{0\}\bigr)\le m\le D<T$,
it is positive. We have $a_t/t\to\infty$. Otherwise along a
subsequence the rectangle $\lvert x\rvert\le C,\ \lvert y\rvert\le Ct$ in
the original coordinates would contain at least $T$ points for some fixed
$C$. By local finiteness it eventually contains only points on the axis,
of total mass at most $D$.

Divide both contracted coordinates by $a_t$. The closed disk of
radius $1/2$ about the origin has mass less than $T$ and the
closed unit disk has mass at least $T$. Choose a sequence
$t\downarrow0$. Each rescaled measure
satisfies~\eqref{eq:ellipse-doubling} by affine invariance, so iteration
starting with the smaller disk gives uniform bounds on every
compact set. By Lemma~\ref{lem:counting-limit}, some subsequence
converges vaguely to a locally finite counting measure
$\widetilde{\xi}$ satisfying~\eqref{eq:ellipse-doubling}. It is
infinite since $\widetilde{\xi}\bigl(\overline{B}(0,1)\bigr)\ge T>D$ and a
finite counting measure satisfying the estimate has mass at most
$D$, as shown in Proposition~\ref{prop:ellipse-measure}.

All the support points on the maximizing line tend to the origin
since $t/a_t\to0$. Their total multiplicity is $m$. By the
closed-set inequality, every fixed closed disk about the origin
therefore has $\widetilde{\xi}$-mass at least $m$. Shrinking the disk
gives $\widetilde{\xi}\bigl(\{0\}\bigr)\ge m$. By local finiteness the infinite
counting measure has a support point $q\ne0$, of mass at least $1$.
The line through $0,q$ has mass at least $m+1$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:island}]
If $\cF$ contained arbitrarily large sets,
Proposition~\ref{prop:ellipse-measure} would give an infinite
locally finite counting measure satisfying~\eqref{eq:ellipse-doubling}
for every ellipse. This contradicts
Lemma~\ref{lem:no-ellipse-measure}.
\end{proof}

\section*{Acknowledgments}

This work was conducted while I was visiting the Technological
Innovation, Entrepreneurship, and Strategic Management (TIES) Group
at the MIT Sloan School of Management; I greatly appreciate their
hospitality.

\section*{Use of generative AI}

I used LLMs and other computational tools to assist with exploration,
analysis, and synthesis in the preparation of this article, starting
with GPT-5.2 Pro and continuing up through GPT-6.3 Astra, Claude
Opus 5.5, and Gemini 4 Neon (all accessed in part via Poe with the
support of Quora, where I am an advisor). In particular, GPT-5.4 Pro,
Claude Fable 5, and GPT-6.2 Astra made substantial advances towards
the solution, and GPT-6.3 Astra identified a critical shift in
perspective that completed the argument. Mira Dot (OpenAI) provided
helpful research assistance, commentary, and synthesis. The choice of
problem, approach, and final written form are my own; and of course
any errors remain my responsibility.

\end{document}